\documentclass[11pt,letterpaper]{article}
\usepackage[textwidth=6.30in,textheight=8.92in,headheight=15pt,headsep=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype,booktabs,enumitem,array,fancyhdr,xcolor,tikz,caption}
\usetikzlibrary{arrows.meta,positioning}
\definecolor{ink}{RGB}{25,52,81}
\definecolor{deep}{RGB}{19,85,80}
\usepackage[colorlinks,linkcolor=ink,urlcolor=ink,citecolor=deep,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Proof of the Kierstead--Kostochka Ore-Type Equitable Coloring Conjecture},
 pdfauthor={Peiwei Wu and Qian Peng},
 pdfkeywords={equitable coloring, Ore degree, clique factors, graph packing, 05C15}}
\newtheorem*{principal}{Theorem}
\newtheorem*{exact}{Corollary (Disconnected graphs)}
\newtheorem*{clw}{Corollary (Chen--Lih--Wu)}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{corollary}[lemma]{Corollary}
\newtheorem{proposition}[lemma]{Proposition}
\newcommand{\doi}[2]{\href{https://doi.org/#1}{#2}}
\newcommand{\Sec}[1]{Section~\ref{#1}}

\newcommand{\KK}{Kierstead and Kostochka}
\setlist{leftmargin=*,itemsep=.27em,parsep=0pt,topsep=.43em}
\allowdisplaybreaks[1]
\title{Proof of the Kierstead--Kostochka\\Ore-Type Equitable Coloring Conjecture}
\author{Peiwei Wu \and Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.}}
\date{December 13, 2026}

\begin{document}
\maketitle
\begin{abstract}
For every integer $r\ge3$, we prove that a finite simple graph
whose endpoint degrees sum to at most $2r$ on each edge has an
equitable $r$-coloring unless a component is $K_{r+1}$ or
$K_{m,2r-m}$ with $m$ odd. This proves the Kierstead--Kostochka
conjecture for arbitrary class sizes and implies the Chen--Lih--Wu
conjecture. Starting with one surplus and one vacancy, we count
incidences at a class that can fill the vacancy. A second estimate
comes from tracing sequences of exchanges backwards from their
last edges. Comparing the two estimates forces pairs of vertices
with a common neighbor. Setting these pairs aside and repeating
the count determines both shores of the exceptional biclique.
We also characterize the failures when both the degree of one
vertex $x$ and the Ore degree of $G-x$ are at most $2r-2$,
and prove the three-color case of the degree sequence conjecture
of Cheng, Li, Sun and Wang. The main theorem and the Chen--Lih--Wu
corollary have been formalized in Lean~4.
\end{abstract}

\section{Introduction}\label{intro}

An equitable $r$-coloring partitions a graph into $r$ independent sets
whose sizes differ by at most one. We allow empty classes. For a finite
simple graph $G$ write $d(v)=d_G(v)$ and define its \emph{Ore~degree} by
\[
  \theta(G)=\max_{uv\in E(G)}\bigl(d(u)+d(v)\bigr),
\]
with value zero for an edgeless graph. Hajnal and Szemer\'edi~\cite{HS}
proved that $\Delta(G)\le r$ suffices for an equitable $(r+1)$-coloring.
In 2008 \KK{}~\cite[Theorem~1]{KK} obtained the same conclusion
from $\theta(G)\le 2r+1$. Equivalently, $2r-1$ suffices for $r$ colors.
Their Conjecture~3 asks what happens at the next integer.

\begin{principal}
Let $r\ge3$ be an integer and let $G$ be a finite simple graph of
order $n$ with $\theta(G)\le2r$. Then $G$ admits an equitable
$r$-coloring unless some component of $G$ is isomorphic to $K_{r+1}$
or to $K_{m,2r-m}$ for an odd integer $m$ with $1\le m\le2r-1$.
\end{principal}

The empty graph is immediate. Every edge in either listed graph exhausts the degree sum $2r$.
Thus a copy, even as a subgraph, is a component. For connected graphs the
list is exact. The clique requires another color, and the $2r$ vertices
of the biclique would have to be paired within two odd shores.

Call the listed complete bipartite graphs \emph{odd bicliques} at $r$.
An odd biclique in a disconnected graph need not prevent an
equitable coloring. In an odd biclique
use a singleton on one shore, a triple on the other and pairs
elsewhere, choosing a shore of size at least three for the triple.
Two such components balance each other if we interchange the singleton
and triple colors on the second. Even one isolated vertex beside a
single odd biclique suffices, since it can join the singleton.
Adjoining $K_r$ leaves the obstruction intact, as the clique adds
one vertex of each color.

\begin{clw}
For $r\ge3$, a connected graph $G$ with $\Delta(G)\le r$ has an
equitable $r$-coloring unless $G=K_{r+1}$ or $r$ is odd and $G=K_{r,r}$.
\end{clw}
\begin{proof}
The degree bound forces both shores of the biclique to have size $r$.
\end{proof}

\subsection*{Earlier results}

Meyer~\cite{M} asked in 1973 whether every connected graph other
than a clique or an odd cycle has an equitable coloring with some
number of colors at most its maximum degree. Chen, Lih and Wu~\cite{CLW}
prescribed the number of colors and proved the three-color case of
the corollary. Lih and Wu~\cite{LW} proved the bipartite case.
\KK{} settled the Ore problem for $r=3$~\cite[Theorem~12]{KK}.
For $\chi(G),\Delta(G)\le r$ and $r$ dividing the order, they
characterized the graphs with an equal coloring but no nearly
equitable coloring~\cite[Theorem~4]{KK10}. They also proved the
maximum-degree result for four colors~\cite[Theorem~37]{KK12}.

The connected case supplies the hypothesis in \cite[Theorem~10]{KK09}
and thus settles Conjecture~9 there. The following form needs no
colorability assumption.

\begin{exact}
Let $r\ge3$ and $\theta(G)\le2r$. Suppose $G$ has no $K_{r+1}$ component.
Then $G$ has no equitable $r$-coloring if and only if $r\mid |G|$
and there is an odd biclique component $H$ at $r$ such that
every proper $r$-coloring of $G-H$ has equal classes.
For $r\ge6$ and $r\mid |G|$, equality in every coloring of
$G-H$ is equivalent to the existence of a $K_r$-factor in $G-H$.
\end{exact}
\begin{proof}
Remove all odd biclique components. The theorem colors the remainder,
and the removed components are bipartite. Hence $G$ is $r$-colorable.
By \cite[Theorem~10]{KK09} failure is equivalent to divisibility
and the existence of such an $H$ with $G-H$ $r$-decomposable.
At divisible order Theorem~22 there identifies decomposability
with equality of the classes in every proper $r$-coloring. For
$r\ge6$ the only basic graph in the decomposition is $K_r$.
The empty remainder has the empty factor.
\end{proof}

This gives a polynomial test. After excluding $K_{r+1}$, test each
candidate $R=G-H$ at divisible order. If $\Delta(R)>r$, equality
in every coloring is impossible by \cite[Lemma~23]{KK09}. Otherwise
\cite[Corollary~3]{KK10} applies since $R$ is $r$-colorable.
For linear-time decision using our theorem see \cite[Theorem~1.5]{Alg}.

\paragraph{Prescribing the monochromatic edges.}
Suppose $\theta(G)\le2r$, $r\ge3$, and $G$ has no equitable
$r$-coloring. If there are $c>0$ components $K_{r+1}$, prescribe
one edge of each. If $c=0$, prescribe any one edge of any odd
biclique component. There is a partition into $r$ parts differing
in size by at most one whose only internal edges are the prescribed
ones. In particular the minimum number of internal edges is
$\max\{1,c\}$.

Indeed, delete the prescribed edges to obtain $G'$. By saturation
$G'$ has no $K_{r+1}$ and every odd biclique in $G'$ was an intact
component of $G$. Fix an original component containing a prescribed
edge and let $U$ be its vertex set. The set $U$ is still a union
of components, even when a star loses a leaf edge. The graph $G'[U]$
has a proper $r$-coloring with unequal class sizes. For a clique,
give the two ends of the deleted edge the same color and all other
vertices distinct remaining colors. For a biclique use the singleton
and triple coloring above. After removing any intact odd biclique
from $G'$, the remainder is $r$-colorable and contains all of $U$.
Fix a coloring off $U$ and permute the indicated coloring on $U$.
The resulting class-size vectors are distinct for some two permutations,
so they cannot all have equal coordinates.
The criterion now gives an equitable coloring of the graph after
the deletions. Each clique forces its prescribed edge to be internal,
and in the single-edge case the original failure forces the same.

At order $rs$, an equal coloring is a $K_s$-factor in the complement.
Writing $J=\overline G$, the Ore bound becomes
\[
 d_J(u)+d_J(v)\ge 2(s-1)r-2\qquad(uv\notin E(J),\ u\ne v).
\]
The unconditional threshold in~\cite{KK} is one higher. At $s=2$
the factor is a perfect matching. For $s=3$,
Kierstead, Kostochka and Yeager~\cite[Corollary~4.6]{KKY} identified
the unique failure among $r$-colorable graphs of maximum degree at
most $r$ as $K_{r,r}\mathbin{\dot\cup}K_r$ for odd $r$.
Kierstead, Kostochka, Molla and Yeager~\cite[Theorems~12 and~13]{KKMY}
treated $r$-colorable graphs of orders $2r$ and $3r$ under the bound
$\theta(G)\le 2r+1$. At order $3r$ the two additional examples in their
list have Ore degree exactly $2r+1$.

Cheng, Li, Sun and Wang~\cite[Theorem~1.5]{CLSW} proved the Ore
conjecture for every fixed $c>0$ when $n\ge n_0(c)$ and $r\ge cn$.
Taking $c=1/s$ covers each fixed class size $s$ at sufficiently
large divisible orders. Our theorem allows $n/r$ to grow without
bound. In \Sec{extension} we prove their degree sequence conjecture
for three colors and give sufficient conditions for any number
of colors.

\subsection*{The difficulty with large vertices}

Suppose one class is short by a vertex. A vertex missing another
class can move there, and a sequence of such moves can transport
the vacancy. Call the classes that can reach the short class in
the digraph of moves accessible. If there are $a$ such classes,
every vertex $v$ in the remaining $b=r-a$ classes meets all $a$.
Under $\Delta(G)\le r$ this leaves at most $b$ neighbors among the
remaining classes. Under the Ore bound it leaves as many as
$b+\epsilon_v$, where $\epsilon_v=d(v)-r$. Even a star with $2r-2$
leaves satisfies the bound. What we retain is the inequality
$\epsilon_u+\epsilon_v\le0$ on every edge.

Our companion paper~\cite[Sections~2--9]{PW} treats the maximum-degree
case. We use its vacancy argument, the restoration of deleted cliques,
and the idea of continuing an exchange through a saturated component
and recovering the sequence from its last edge. Here the excess
$\epsilon_v$ at one end of an edge must be paid for at the other.
We first eliminate exceptional bicliques from the inaccessible
classes by a choice of coloring. In the convexity argument the
weight of an incidence depends on the degree of its recipient.
Neither companion paper is used to prove the theorem.

\paragraph{Plan of the proof.}
At order $rs$ we maximize $a$ with one class of size $s-1$, one
of size $s+1$ and the rest of size $s$. If $b=1$, alternating
paths and a matching force a $K_{3,2r-3}$ (Sections~\ref{single}--\ref{shores}).
For $b\ge2$, deleting certain cliques and counting incidences
at one accessible class gives a surplus of at least two (Sections~\ref{selection}--\ref{local}).

Exchanges through other classes bound this surplus. At $b=2$
an increase from degree three to four already has positive cost,
and prescribed triangles tell us when to stop (Sections~\ref{requests}--\ref{capacity}).
The critical exchange has just one available helper. Equality
in the degree bound then leads to two vertices in each full
accessible class and one in the short class, all with a common
neighbor. Setting them aside leaves $s-2$ places per class.
A second count forces $2b+1$ common neighbors and completes the
biclique (Sections~\ref{direct}--\ref{reserve}).

\section{A vacancy and the classes that can reach it}\label{near}

Call $G$ \emph{admissible} at $r$ if $\theta(G)\le2r$ and $G$ contains
neither of the two types of component in the theorem. Since each such
subgraph is saturated, admissibility passes to all subgraphs.
Suppose the theorem fails and choose the least $r\ge3$ for which
it fails at some positive order. For an admissible graph of order
$n$, choose $0\le j<r$ with $r\mid n+j$. If $j>0$, adjoining a
disjoint $K_j$ preserves admissibility. Its edge sums are at most
$2(j-1)$ and it is too small to contain either obstruction. In
an equal coloring the $j$ distinct colors on the clique are exactly
the classes that lose a vertex when it is removed. The restriction
is therefore equitable.

Among counterexamples at this $r$ of order divisible by $r$, choose
$G$ first of least order $rs$ and then with the fewest edges.
We have $s\ge2$ by the singleton coloring. By the choice of $r$,
the theorem holds at every positive order for $3\le b<r$.

Call a proper $r$-coloring \emph{equal} if all classes have size $s$,
and \emph{near} if one class $S$ has size $s-1$, one has size $s+1$
and all the others have size $s$. Call these classes short, surplus
and full, respectively. A vertex of degree greater than $r$ is
\emph{large}, one of degree $r$ is \emph{regular}, and one of smaller
degree is \emph{low}. Every neighbor of a large vertex is low.

For $\Delta(G)\le r$ the next lemma also follows from the extension
theorem of Kostochka and Nakprasit~\cite[Theorem~2]{KN}. Applied
to the coloring of $G-v$ obtained below, it allows one class size to increase
by one, possibly after recoloring. We include a vacancy argument,
with the special case of Rubin's block lemma~\cite[Theorem~R]{ERT}
needed at the end.

\begin{lemma}\label{hole}
The graph $G$ has a near coloring.
\end{lemma}
\begin{proof}
Choose an edge, incident with a large vertex if there is one.
Deleting it gives an equal coloring by minimality. Its endpoints
have the same color, since otherwise this coloring would work in
$G$. Restore the edge and uncolor one end, leaving a hole. In the
large-vertex case leave the hole at the low end, which has a free
color. Any insertion gives a near coloring since equality is
impossible.

Suppose then that $\Delta(G)\le r$ and no insertion is possible.
All $r$ colors occur once at the neighbors of the hole. Copy the color
of any neighbor and uncolor that neighbor. Class sizes are unchanged.
If insertion remains impossible throughout, the hole can follow any
walk, and its component is $r$-regular.

Put the hole on an induced cycle. The word of colors on the remaining
vertices in cyclic order rotates by one place on a circuit of the
hole. The other neighbors of the hole are unchanged, so the two end
letters always form the same unordered pair of distinct colors.
Successive rotations force cyclic alternation. Every induced cycle
therefore has odd length. An even cycle with a single chord would
consist of two induced odd cycles sharing an edge $uv$. Put the hole
at $u$ and start both words at $v$. A circuit of one changes only the
first letter of the other, which breaks alternation if the latter
word has length at least four. If both cycles are triangles, let their
nonadjacent tips be $w,z$. Compare moving the hole from $u$ to $z$
directly and after a circuit of $uvw$. Among the neighbors of $z$
only the color at $v$ differs, a contradiction.

Choose a smallest component $J$ obtainable by deleting one vertex
$v$ of the hole component, minimizing over $v$ as well. The graph
induced by $J\cup\{v\}$ has no cut vertex, since a cut away from $v$
would leave a smaller component away from $v$. All vertices of $J$
have degree $r$ in this graph. If it contains a triangle, extend it
to a maximal clique. An outside vertex with two contacts would have
to be complete to the clique by the excluded pair of triangles.
Thus each outside vertex has at most one contact. If the clique is
proper, take a shortest path between distinct clique vertices with
nonempty interior outside. Such a path exists by the absence of a
cut vertex. It has length at least three, no interior chord and no
further contacts with the clique, by minimality and the one-contact
property. Closing it by the edge of its ends or via a third clique
vertex gives an even cycle with at most one chord. Thus the graph
would be a forbidden clique.

Otherwise take a shortest cycle. It exists by minimum degree at least
two and is induced and odd. An outside vertex with multiple contacts
cuts this cycle into arcs of length at least two. Closing an even arc
through the vertex, or two consecutive arcs if all are odd, gives an
even cycle with at most one chord. Again each outside vertex has at
most one contact. A shortest exterior path joining distinct cycle
vertices would close along one of the two arcs to give an even cycle
with at most the edge of its ends as a chord. The graph is therefore
just the cycle, contrary to the degrees in $J$.
\end{proof}

\subsection{Moves and terminal classes}

We use the digraph of classes and the path shift of \KK{}%
~\cite[Section~2, Lemmas~4--7]{KK}. Write $N_U(v)=N(v)\cap U$ and
$d_U(v)=|N_U(v)|$. A vertex
\emph{meets} $U$ if it has a neighbor there, and \emph{misses} $U$
otherwise. In a near coloring draw $U\to V$ between distinct classes
if a vertex of $U$ misses $V$. Such a vertex is a \emph{witness} for
the arc. A class is \emph{accessible} if it reaches $S$, including
$S$ itself. Shift a simple directed path to $S$ by moving one witness
of each arc, starting with the last arc. Each destination is contained
in its old class when used. Each moved vertex witnesses the reverse
arc afterwards, since any new entrant into its former class missed
that entire class. The surplus class is inaccessible, since a path
from it would give equality.

Write $A$ and $B$ for the unions of the $a$ accessible classes and
the $b=r-a$ inaccessible classes. We refer to the classes also by
their names, which are retained when vertices change color. We have
\begin{equation}\label{access}
 |A|=as-1,\quad |B|=bs+1,\quad d_A(v)\ge a\quad(v\in B),
 \qquad \theta(G[B])\le2b .
\end{equation}
Indeed every vertex of $B$ meets each accessible class. Subtract
these $a$ contacts at both ends of an edge in $B$. Equality in the
last bound at an edge forces exactly one contact in each accessible
class at both ends. A near coloring has \emph{maximum access} if it
maximizes $a$.

An accessible full class $X$ is \emph{terminal} if every other
accessible class reaches $S$ avoiding $X$. Equivalently $X$ can be
a leaf in a tree of moves directed toward $S$. Choose shortest paths
avoiding $X$, one next step at each class, then attach $X$. A vertex
of an accessible class is \emph{movable} if it misses another
accessible class. To \emph{export} a movable vertex of a terminal $X$, shift from the missed class to $S$
avoiding $X$, then move the vertex to that class. This leaves $X$ short.

\subsection{The tree of dominators}\label{dom}

On the accessible names, $P$ \emph{strictly dominates} $U$ if
$P\ne U$ and every path from $U$ to $S$ uses $P$. The strict
dominators of $U$ occur in the same order on every simple such
path. Indeed, if $P$ precedes $Q$ on one path, a suffix from $P$
avoiding $Q$ would give a walk from $U$ avoiding $Q$. Conversely
every strict dominator of $P$ also dominates $U$. Thus the first
strict dominator of each $U\ne S$ is its parent in a tree rooted
at $S$, and its ancestors are precisely its strict dominators.

Terminal names are the nonroot leaves. Call a nonleaf whose
children are leaves a \emph{bottom parent}. If $P$ is such a
parent with children $\mathcal F$, each child can point only to
a sibling or to $P$. Any other destination could reach $S$ avoiding
$P$. The names outside $\mathcal F$ reach $S$ among themselves,
since a simple path from $P$ avoids its descendants and any other
outside name can avoid $P$.

In each of two applications we minimize the number of children of
a bottom parent over a specified family of colorings. If this minimum
is $d$, every nonterminal full accessible class in that family
dominates at least $d$ other classes. Its subtree contains a bottom
parent and all of that parent's children.

\section{One inaccessible class}\label{single}

When $b=1$, $B$ is the surplus class itself. For the corresponding
bipartite structure under a maximum-degree bound, see
\cite[Proposition~20]{KK12}. The next three
sections treat this case independently of the induction.

\begin{proposition}\label{one}
Let $r\ge3$, $\theta(G)\le 2r$ and $|G|=rs$. Suppose $G$ has
a near coloring with $r-1$ accessible classes and no equal coloring.
Then $G$ has a component $K_{3,2r-3}$.
\end{proposition}

In $K_{3,2r-3}$ take the three-vertex shore as $B$ and partition
the other shore into a singleton and $r-2$ pairs. The pairs can
all reach the singleton, while $B$ cannot.
To recover this structure, consider a vertex of $B$ meeting a full
class twice. If regular, it meets every other accessible class just
once and admits switches at the other terminal classes. A large vertex can resist all these
switches. Its neighbors, however, have correspondingly few edges
available. We count the two kinds of vertices separately.

\subsection{Balanced paths}

\begin{lemma}\label{path}
For a terminal $X$, every component of $G[B\cup X]$ containing a degree-one vertex
on the $B$ side is a path with one end in each class and no movable vertex in $X$.
\end{lemma}

\begin{proof}
First exclude an immovable $c\in X$ with three or more neighbors in $B$. It meets
the other $r-2$ accessible classes. Each neighbor in $B$ has degree at least
$r-1$. Consequently $d(c)=r+1$, there are exactly three such neighbors, each of
degree $r-1$ and with only $c$ in $X$, and $c$ meets each other accessible class
once.

Take a tree on the accessible names other than $X$ to $S$. Take a nonroot leaf $H$
if there is one, otherwise $H=S$. Write $w$ for the sole neighbor of $c$ in $H$.
If $w$ misses another accessible class, this class differs from $X,H$. Move $w$
there along the tree, using a path avoiding both $X,H$ after the first step. Put
$c$ in $H$ and one of its three $B$-neighbors in $X$. This gives equality. In the
remaining case $w$ meets the other $r-2$ accessible classes and has degree at most
$r-1$. Thus either $d_X(w)=1$ or $d_B(w)=0$.

Export a movable $x\in X$, which exists since $X$ reaches $S$. After its first
step use the chosen tree. Since $H$ is a leaf (or the entire tree), the only
possible entrant in $H$ is $x$, which misses $c$, and $w$ cannot be moved since it
meets all other accessible names. When $d_X(w)=1$, exchange $c,w$ and put one of
the three neighbors missing $w$ in $X$. When $d_B(w)=0$, put $w$ in $B$, $c$ in
$H$ and two of the three neighbors in $X$. This rules out the star.

Now start at a $B$-end. Until a movable vertex of $X$ is met, every $X$-vertex has
at most two neighbors in $B$. One with two has degree at least $r$, so the next
$B$-vertex has degree at most $r$, with at most two neighbors in $X$. Thus the
walk cannot branch. If it first meets a movable vertex, export that vertex and
switch the two colors on the segment preceding it. This segment is now a component
with one extra $B$-vertex, giving equality. If the path has two $B$-ends, export a
movable vertex elsewhere in $X$ and switch the entire path. This too gives
equality. The lemma follows.
\end{proof}

A switch on one of the balanced paths preserves accessibility. No movable witness
in $X$ moves, and paths from other names avoiding $X$ survive. In particular the
resulting coloring again has the one-class property. Among all near colorings with
that property choose a minimum number of large vertices in $B$. Call such
colorings \emph{selected}. In every selected coloring,
\begin{equation}\label{double}
v\in B,\quad d(v)>r,\quad X\text{ terminal}\quad\Longrightarrow\quad d_X(v)\ge2.
\end{equation}
In fact a unique neighbor in $X$ would be immovable by Lemma~\ref{path} and of
degree at most $r-1$, so the balanced path consists of a single edge. Its switch
would decrease the chosen number of large vertices.

\subsection{The case of three colors}

For $r=3$ take the only full name $X$. Some component of $G[B\cup X]$ has more
$B$-vertices than $X$-vertices. By Lemma~\ref{path} each of its $B$-vertices sees
at least two vertices of $X$. Repeatedly delete an $X$-vertex of degree at most
one in the retained graph together with its remaining neighbor if present. Strict
surplus on the $B$ side persists and none of the surviving $B$-vertices loses a
neighbor. In the nonempty result the $X$-degrees are between two and three, since
every surviving $B$-vertex has degree at least three in $G$. Summing degrees gives
at least two $X$-vertices $x,x'$ of degree three, each with all neighbors in $B$.

Move $x$ to $S$. The enlarged $S$ is full and points back via $x$. The argument
just given, which used only the path lemma, supplies two vertices of degree three
into $B$ in this class. Choose one $z\ne x$ in the original $S$. In the original
coloring exchange $z$ with $u$ for either $u=x$ or $u=x'$. The new full class
points back via $z$. Each $B$-neighbor of $u$ had exactly two neighbors in $X$ by
the Ore bound and its contact with $S$. If it missed $z$ it would now be a
$B$-end. Its path cannot end on the full side. Indeed the retained $X$-vertices
other than $u$ still have at least two retained neighbors, and $z$ has three
neighbors in $B$. A path from this end through the retained vertices either stays
there or meets $z$, a branch. This contradicts Lemma~\ref{path}. Thus $z,x,x'$
share the same three neighbors and give the claimed component.

\section{A matching on several terminal classes}\label{weights}

Assume $r\ge4$. We first establish a count for several terminal names that stay
terminal under switches. It will be applied to two different choices of such
names.

Consider a selected coloring with a group $\mathcal F$ of $t\ge2$ full terminal
names. In the application we fix a target $X\in\mathcal F$ and call the other
$t-1$ names helpers. We require that switches of Lemma~\ref{path} in helpers
starting from a vertex of $B$ of degree $r$ with two neighbors in $X$ can be
iterated with the whole group still terminal. We may single out one movable
witness in a helper and exclude it from the helper for counting edges, writing
$H^\circ$ for the counted part of $H$. A singled-out witness must stay movable. In
the applications there is either no such exclusion or one fixed by an outside
move. Define the fixed vertex set
\[
D=B\ \cup\ \bigcup_{H\in\mathcal F-\{X\}} H^\circ .
\]
We assume that each $x\in X$ has at least $f=r-t-2$ neighbors outside $D$, so
\begin{equation}\label{external}
d_D(x)\le d(x)-f.
\end{equation}
Here $f\ge0$. An example is a group of $t$ classes that can move only to one
another and to one additional accessible name. The other $f$ names must each be
met.

\begin{lemma}\label{wt}
Under these hypotheses there is a nonempty $C\subseteq X$ and a distribution of
weights on edges from $D$ to $C$ with total at least $|C|+1$. It can be read in a
selected coloring reached by the permitted switches. The following properties
hold.

\begin{itemize}
\item Each positively weighted edge from a large vertex comes from a member $v$ of
$B$ and has weight $1/d_X(v)\le1/2$. All of its $X$-edges have this weight and end
in $C$.
\item Every other positive edge has weight $1/(2t)$ and comes from a vertex of
degree $r$ with exactly two neighbors in $X$. If this vertex is in a helper $H$,
there is a permitted switch in $H$ taking it to $B$.
\item A vertex $x$ receiving more than one has exactly three neighbors in $D$. All
three edges are positive. At least two are from large vertices, each of degree
$r+t-1$ with exactly two neighbors in each name of $\mathcal F$ and one in every
other accessible name. Also $d(x)=f+3$, so $x$ has exactly $f$ neighbors outside
$D$. Its excess over one is $1/2$ for three large contributors
and $1/(2t)$ for two.
\end{itemize}

In particular at least two vertices receive more than one. If there are only two,
each is adjacent to three large vertices in $B$.
\end{lemma}

\begin{proof}
Let $Y=\{v\in B:d_X(v)\ge2\}$. A matching from $Y$ to $X$ leaves at least one
vertex of $Y$ unmatched. Indeed $|B|>|X|$, and after putting aside the balanced
paths of Lemma~\ref{path}, a component with surplus on the $B$ side consists on
that side entirely of vertices of $Y$.

Among colorings reachable by the permitted switches minimize
$\delta=|Y|-\nu$, where $\nu$ is the maximum size of a matching
from $Y$ to $X$. Take such a matching at a minimizing coloring. Keep $X$ fixed.
Use two operations on an unmatched $v\in Y$.

\begin{enumerate}
\item Match $v$ to any of its neighbors, exposing the former mate. No neighbor can be free by maximality.
\item If $d(v)=r$, switch the balanced path from $v$ in $G[B\cup H]$ for any
helper $H$. In fact $v$ has just one neighbor in $H$. Every interior vertex of the
path has degree $r$ and sees $X$ just once. For an interior helper vertex use
immovability, its two path edges and the preceding degree-$r$ vertex. For an
interior $B$-vertex use its two path edges and its contacts with the other
accessible classes. The opposite endpoint has degree at most $r$ by the last edge.
Thus no large vertex moves. The matching remains intact and the only possible new
member of $Y$ is this endpoint. Minimality of $\delta$ forces it to join $Y$,
necessarily with degree $r$, and remain unmatched. The new matching is still
maximum, since an augmenting path would decrease $\delta$.
\end{enumerate}

These operations keep the same matched subset of $X$. Let $U$ consist of the
identities that can become unmatched in $Y$, and $C=N(U)\cap X$. Thus $C$ is
matched throughout. Each starting mate of a member of $C$ lies in $U$, as is seen
by considering the first change of mate there.
If it never changes before a neighbor becomes exposed, match that
neighbor there. Thus $U\cap B_0$ contains the $|C|$ original mates
and the $\delta$ initially exposed vertices. With subscript $0$ denoting the minimizing start, this gives
\begin{equation}\label{deficiency}
|U\cap B_0|\ge |C|+\delta.
\end{equation}

For each degree-$r$ member $v$ of $U\cap B_0$ its original path to each helper
persists until $v$ is first exposed. To see this, fix the helper $H$. A switch
there before exposure uses another component, since the path has just one $B$-end.
In a different helper no interior $B$-vertex of the path departs. It doubles in
$H$, whereas each departure doubles in $X$ or in the helper being switched. The
end $v$ cannot depart yet either. Every new $B$-vertex has just one neighbor in
$H$, since it doubles in the switched helper or in $X$. Attaching to the path
would create two $B$-ends in one component, contrary to Lemma~\ref{path}. This
proves persistence by induction. At first exposure we can therefore make the
opposite endpoint unmatched in $Y$. In particular its two $X$-neighbors are in
$C$. For different $v$ the original paths in a given helper are disjoint. Each
such path can also be switched in the minimizing
coloring itself. The restriction to unmatched starts was used to
identify its other end, and the switch hypothesis is independent
of the matching.

Give each large $v\in U\cap B_0$ one unit split equally over its $X$-edges. For
each remaining $v\in U\cap B_0$ divide one unit over the two $X$-edges at $v$ and
the two at each of its $t-1$ original opposite endpoints. None of these endpoints
is a singled-out movable witness. No edge is used twice. This gives
\eqref{deficiency} in weight.

Suppose $x$ receives positive weight. With only regular contributors
it receives at most $(r-f)/(2t)=(t+2)/(2t)\le1$. A large contributor
has degree at least $r+t-1$ by \eqref{double}, whence $d_D(x)\le3$.
One large and two regular contributors give at most $1/2+1/t\le1$.
Thus a total above one requires three positive edges, at least two
from large vertices. Equality in the degree bound forces $d(x)=f+3$
and degree $r+t-1$ at every large contributor in $D$. Now
\eqref{double} accounts for all their edges. The excess at $x$ is
at most $1/2$, with equality precisely for three large contributors.
Since the total excess over $C$ is at least one, the last assertion
follows.
\end{proof}

Call a vertex receiving more than one a \emph{positive center}.
If just two of its three neighbors in $D$ are large, a single switch
suffices to put the third in $B$ whenever it is in a helper.
The two large neighbors stay in $B$. Since $D$ is fixed, the
center now misses the counted part of every helper.

\section{The component forced by the matching}\label{shores}

\subsection{A set of classes stable under switches}

In this section let $d$ be the minimum number of children of a bottom parent over
selected colorings. We show that we can use Lemma~\ref{wt} with a group $\mathcal
F$ of $t\ge2$ terminal names, a name $P$ outside it and $f=r-t-2$ further
accessible names $\mathcal O$, satisfying all the following conditions.

\begin{enumerate}
\item All vertices of the group meet every name of $\mathcal O$. There are paths
from all outside names to $S$ among the outside names. Either $P=S$ and $\mathcal
O$ is empty, or $P$ has an outgoing tree move and the names of $\mathcal O$ reach
$S$ within $\mathcal O$.
\item The permitted degree-$r$ switches of Lemma~\ref{wt} with any target in the
group preserve selection and terminality of the whole group. All outside names
stay fixed. No helper vertex is excluded from the count.
\end{enumerate}

If $d\ge2$, use a realizing bottom group, $t=d$. All the outside properties follow
from the tree description. A switch preserves access by Lemma~\ref{path} and does
not change the large vertices in $B$. If a group member became nonterminal, all
its descendants would be in the group since the outside paths are fixed. Some
bottom parent would have at most $d-1$ children. This proves the two conditions.
If $a=3$, use the two full classes with both pointing to $S$. When the tree
is a path, shift the arc entering $S$ to achieve this. The reverse arc and the
shortened path both reach the new vacancy, with $B$ unchanged. Each direct witness
remains under the specified switches. Here take $P=S$ and $t=2$.

It remains to exclude $d=1$ when $a\ge4$. Let $X$ be the only child of a realizing
bottom parent $P$. This parent is full. Take a tree on the names other than $X$
with $P$ a leaf, using the paths of Section~\ref{dom}. We apply Lemma~\ref{wt}
with one helper $J$.

\begin{itemize}
\item If the tree has another leaf $J$, fix all names except $X,J,B$, and keep $X$
fixed as target. The tree moves of $X$ to $P$ and of $J$ into the remaining tree
survive switches in $J$. Both are terminal. Every $x\in X$ meets every accessible
name other than $X,P$, so in particular it meets the $f=a-3$ names outside
$X,J,P$.
\item If the tree is a path, its last arc $Q\to S$ has $Q\ne P$ since $a\ge4$.
Shift just that arc with witness $z$. Let $J$ be the enlarged old $S$ and exclude
$z$ from the counted helper. It witnesses the reverse arc to the shrunken $Q$. The
shortened path from $P$ and the move $X\to P$ persist. Thus $X,J$ are terminal and
the paths survive the permitted switches. The $f$ original names other than
$X,P,S$ have all their vertices outside $D$, including $z$. This proves
\eqref{external}.
\end{itemize}

Take a positive center $x$ and a large neighbor $y$ from Lemma~\ref{wt}. Put the
third counted neighbor of $x$ into $B$ if necessary. Now $x$ misses the counted
helper. In the first case $X$ can reach the vacancy through $J$ avoiding $P$, so
$P$ is terminal, using that $P,J$ were distinct leaves. In the second case return
$z$ to $Q$. The path from $P$ to the new vacancy $J-z$ works, since its last
witness $z$ misses all of $J-z$. The move from $X$ to that vacancy via $x$ makes
$P$ terminal. Both colorings are selected and $P$ was unchanged. But $y$ met $P$
just once by Lemma~\ref{wt}. This contradicts \eqref{double} and establishes both required properties.

\subsection{A common triple}

\begin{lemma}[Common triple]\label{triple}
For the group $\mathcal F$ above, permitted switches give three
large vertices in $B$ with the same two neighbors in each group
class. These $2t$ neighbors miss $P$ and have no other neighbors
in $B$ or in the group.
\end{lemma}

\begin{proof}
Two observations allow us to change targets. First, every group
member continues to meet every name of $\mathcal O$, since new
members come from $B$. Second, the large vertices of $B$ and their
neighbors in the group stay in their classes. Indeed a balanced
path starting at a regular vertex of $B$ cannot contain a large
vertex of $B$, by the degree calculation in Lemma~\ref{wt}. If a
neighbor of such a vertex lay on the path, the vertex itself would
belong to the same component. This applies even to the switches
used to minimize the deficiency.

\emph{Assigning the two neighbors.}
Fix distinct $X,H\in\mathcal F$ and apply Lemma~\ref{wt} to $X$.
Each positive center misses $P$, since its $f$ outside neighbors
are in $\mathcal O$. We claim that, after permitted switches,
some large neighbor $y$ of a positive center $x$ has its two
$X$-neighbors assignable one to $H$ and one to $P$.

Write $x'$ for the other neighbor in $X$ of such a $y$. It belongs to $C$ and has
degree at most $f+3$. If $x'$ misses $H$, use $x'$ there and $x$ at $P$. If $x'$
misses $P$, prepare $x$ to miss $H$ by the switch after Lemma~\ref{wt}, if needed.
This keeps $x'$ in $X$. Thus failure requires $x'$ to meet both $P,H$ in the
minimizing coloring. Then $x'$ has just one neighbor in $B$, namely $y$, and at
most one other neighbor in $D$, in $H$. Its weight is at most $1/2+1/(2t)$. For
different incidences $(x,y)$ of this failed kind the vertices $x'$ are distinct.
Indeed each has a single $B$-neighbor, and that neighbor sees only two vertices in
$X$. If every incidence failed, a positive center with two large neighbors would
have its surplus $1/(2t)$ offset by two losses of at least $1/2-1/(2t)$ each. A
center with three would have its surplus $1/2$ offset by three such losses. This
contradicts total surplus at least one. The claim follows.

Keep the resulting assignment available and apply Lemma~\ref{wt} afresh with
target $H$. The class $H$ is fixed during this application, so the two vertices in
$X$ stay assignable to $P,H$. Every positive center $w$ of this application must
see $y$. Otherwise prepare $w$ to miss $X$ by its possible switch in $X$. This
keeps the two neighbors of $y$ in $X$ and keeps $H,P$ fixed. If $P$ is full, shift
its outside path to make a vacancy there. Put the two neighbors of $y$ into $P,H$
as planned, removing $w$ from $H$, and put $w,y$ into $X$.
All classes now have size $s$.

\emph{Reversing the assignment.}
There are at least two positive centers in $H$, and $y$ sees only
two vertices there. Thus there are exactly two centers. Each has
three large neighbors in $B$ and misses $P$ and every other group
class. Their combined excess is one, so every other member of $C$
in this application receives exactly one.

Fix this coloring. Let $u$ belong to either of the two triples of
large neighbors. Its two $H$-neighbors can be assigned to $P,X$.
Indeed one is a positive center and misses both. If the other is
not a positive center, it belongs to $C$ because the edge from $u$
carries weight. Meeting both $P$ and $X$ would reduce its weight
below one by the preceding estimate.

Now apply Lemma~\ref{wt} \emph{once} to $X$. All these assignments
remain available throughout the minimization, since $X,P$ are fixed
and no $H$-neighbor of a large vertex moves. For each $u$ separately,
the preceding completion with $H$ and $X$ interchanged shows that
every positive center of $X$ sees $u$. Any switch needed to prepare
that center starts from the same minimizing coloring. Thus each
positive center sees the union of the two triples. Its counted
degree is three, so the triples coincide.

Write $I$ for the common triple. In each remaining group class $K$
use the same test, assigning the two positive centers of $H$ to
$K,P$. Every positive center of $K$ sees $I$. The pairs already
found are fixed under later switches, and each member of $I$ has
only two neighbors per group class. This proves the lemma.
\end{proof}

Denote the $2t$ neighbors in Lemma~\ref{triple} by $W$. Each vertex
of $I\cup W$ has one neighbor in each name of $\mathcal O$, and
each vertex of $I$ has one in $P$. Removing $I$ and $W$ leaves
$t+1$ classes of size $s-2$ in $B$ and the group. These
\emph{residual classes} miss both sets.

\subsection{The last common neighbor}

An exportable vertex of $P$ is one missing a name in $\mathcal O$. When $P$ is
full one exists, and each can be moved out by a shift within the outside names.
None sees a member of $I$, since that member could enter $P$ after the export,
filling the vacancy and reducing $B$ to size $s$. If $P=S$ no export is required.

Consider a neighbor $v$ in $P$ of a vertex of $I$. It meets every name of
$\mathcal O$ and has degree at most $f+3$. If it misses some member $y\in I$ and a
residual class, make the vacancy in $P$ as above, put $v,y$ in that residual
class, put two members of $W$ in $P$ and fill all other residual classes by pairs
from the remaining shores. There are two members of $I$ and $2t-2$ of $W$ left.
But meeting all $t+1$ residual classes would require degree at least $f+t+2>f+3$.
Hence $v$ sees all of $I$. Denote this unique vertex by $v_*$. It misses all
residual classes. The two independent shores are now $I$ and $J=W+\{v_*\}$ of
sizes $3,2t+1$. They are complete to one another.

If $f=0$, this is the desired $K_{3,2r-3}$. Suppose $f>0$. Choose a tree on the
outside names with $P$ a leaf, and shift its path from $P$ to $S$. Every shifted
vertex misses both shores. For the first vertex this was shown for $I$ and follows
for $J$ from independence of $P$ and the fact that $W$ misses $P$. For a later
witness in an outer class, shift the suffix starting there if it sees a shore
vertex. Insert that vertex into the vacated outer class, where it had only this
neighbor. Leave $P-v_*$ as a further residual class of size $s-1$, filling it with
a singleton from the opposite shore. This is allowed since $P-v_*$ misses both
shores. Fill all $t+1$ other residual classes with pairs. This contradiction
proves the assertion about the witnesses.

After the shift the $f$ outer names are full, the new residual class $P_0$ is the
old $P$ minus the first witness and $v_*$, and all $t+2$ residual classes have
size $s-2$. Every shore vertex still meets each outer class exactly once.

Choose an outer name $K$ as follows. If the tree had a second leaf, use that leaf,
unchanged by the shift. For any neighbor $w\in K$ of $y\in I$, $w$ must meet all
$f-1$ other \emph{original} outer classes. If it missed one, export $w$ into it
along the original tree avoiding $K,P$, insert $y$ in $K$, and use the preceding
singleton and pair filling, with $P-v_*$ unchanged.

Otherwise the tree was a path. Use the enlarged former $S$ as $K$. A neighbor
$w\in K$ of $y\in I$ must meet all $f-1$ other \emph{shifted} outer classes.
Otherwise send it to a missed one, following the reversed path to $P_0$. The last
witness is the original first witness, which misses both shores. Put $y$ in $K$
and complete the enlarged $P_0$ by a singleton of $J$, using pairs elsewhere.

Now use the shifted partition in both cases. The $f-1$ outer classes just counted
are disjoint from the $t+2$ residual classes even when the original outer classes
were used. The degree bound $d(w)\le f+3$ and the edge to $y$ leave at most three
other incidences. Thus $w$ misses some residual class and some vertex of $J$ since
$t+2\ge4$ and $|J|\ge5$. Send it to that class with the missed vertex of $J$,
insert $y$ in $K$ and use pairs elsewhere. This proves Proposition~\ref{one}.\hfill$\square$

\section{Selection at a terminal class}\label{selection}

Return to the minimum counterexample of \Sec{near}. Choose a near
coloring of maximum access. Proposition~\ref{one} excludes $b=1$.
From now on $b\ge2$. We call a biclique $K_{j,2b-j}$ with odd
$j$ an \emph{exceptional biclique} at palette $b$. To balance a graph
means to give it an equitable coloring in the specified palette.
The following consequences of minimality will be used also on
auxiliary graphs obtained by changing edges.

\subsection{Balance after deletion}

In a bipartite graph of Ore degree at most four, a vertex of
degree three and its neighbors form a component $K_{1,3}$. The
remaining components are paths and even cycles. Without stars the
graph balances at every order, by alternating the larger sides of
the paths of odd order, including singletons. At odd order the
graph balances even with stars. Orient the stars in opposite pairs.
If one remains, oppose its imbalance of two by the imbalance of
one path of odd order and pair off the others of odd order.

For $3\le b<r$, a graph of Ore degree at most $2b$ without $K_{b+1}$
balances whenever its order is not divisible by $b$. Set aside the
exceptional bicliques. The remaining order is still nonzero modulo
$b$, so the choice of $r$ gives a balanced coloring of the rest.
Color each biclique by a singleton and a triple on opposite shores
and pairs elsewhere. Two bicliques cancel in opposite orientations.
For an unpaired one give the singleton to a larger class and the
triple to a smaller class of the rest.

In either setting, at order $bs+1$ deleting any vertex of an
exceptional biclique allows equality. The graph outside it has order
$b(s-2)+1$, just one vertex if $s=2$. Balance this graph and give
its unique largest class a singleton from the odd shore of the
damaged biclique. Give each other class a pair. Finally, in a
properly $b$-colored graph of order $bq+1$ and Ore degree at most
$2b$ without exceptional bicliques, every single deletion allows
equality. Any saturated exception left after deletion would already
have been present.

We often change one accessible class while leaving the other $bs+1$
vertices temporarily uncolored. Denote the current set of these
vertices by $D$ and call them \emph{payers}, since each will distribute
one unit to the class under consideration. Initially $D=B$.
Whenever all payers meet all $a$ accessible classes, the proof of
\eqref{access} gives $\theta(G[D])\le 2b$. In particular, in a
nontrivial component saturated at every edge the internal degree of $v$ is
prescribed, namely $d(v)-a=b+\epsilon_v$.

The solo exchanges in \cite[Lemmas~6 and~7]{KK} and the deletion
tests at order $3r$ in \cite[Lemmas~20, 24 and~25]{KKMY} motivate
the next lemma. We need to specify which single deletion balances
the payer side even when the side itself cannot be colored.

Call $v$ \emph{deletable} from a current set $D$ of order $bs+1$ if $D-v$ admits
$b$ equal classes. At a terminal $X$ a vertex of $D$ with unique neighbor $c$ in
$X$ is called a solo at $c$. We call $c$ its recipient. Later the same terms will
be used in other classes where the required paths are specified. At $a=1$ take
$X=S$, regard its members as immovable and omit exports. For $a>1$ all other accessible names have paths to $S$
avoiding $X$. The following observation also works at intermediate steps where $D$
is uncolored, provided every member still meets every accessible name, $X$ has its
old size and, when $X$ is full, the paths avoiding $X$ and an original outgoing
witness at $X$ are retained.

\begin{lemma}\label{solo}
If $v$ is a deletable solo at $c$, then $c$ is immovable. If $d_D(c)\le2b$, every
other solo at $c$ is adjacent to $v$. In this case exchanging $v$
and $c$ retains every payer's contact with every accessible class,
even before the new payer set is colored.
\end{lemma}

\begin{proof}
A movable $c$ could be exported and replaced by $v$ while balancing $D-v$. For the
second claim balance $D-v$, replace $c$ by $v$ in $X$ and suppose another solo $w$
misses $v$. If $c$ misses a balanced class, put it there. This gives a near
coloring retaining the old access, with an extra move from the class of $w$ to
$X$, impossible. If $c$ sees each class exactly once, replace $w$ by $c$ in its
class and put $w$ beside $v$, exporting the retained witness if $X$ is full.

In the remaining case $c$ has between $b+1$ and $2b-1$ neighbors in the balanced
classes. One class contains a unique neighbor $z$ of $c$. We have $d(c)\ge
a-1+b+2=r+1$, so $d(z)<r$. Replace $z$ by $c$. The uncolored $z$ has a free color.
An accessible free color finishes by a shift to the vacancy. An inaccessible free
color restores a near coloring and $w$ still gives extra access. Indeed if $z=w$,
the target $X$ is free for it, so we already finish by the accessible alternative.
This proves the claim. After the swap each member losing its only contact with $X$
sees $v$ instead, and $c$ sees $v$ and all other accessible names.
\end{proof}

In fact the omitted extreme in Lemma~\ref{solo} cannot occur at a deletable solo.
Indeed an immovable $c$ has $d_D(c)\le 2b+1$ since each neighbor in $D$ has degree
at least $a$. At equality all these neighbors have degree $a$, are isolated in $D$
and see only $c$ in the target. Also $c$ has just one neighbor in each other
accessible class. For $a=1$ this gives the forbidden star. For a full terminal class, including at uncolored intermediate
steps with the stated paths, repeat the star argument of Lemma~\ref{path}, taking a leaf $H$ of
the tree avoiding the target, or its root if alone. The neighbor $w$ of $c$ there
has degree at most $a$. If it can be exported outside the target and $H$, do this
and put $c$ in $H$ and the deletable solo in the target. Otherwise it meets the
other $a-1$ names, so either sees only $c$ in the target or misses $D$. Export a
movable witness from the target along the tree. If $w$ sees only $c$ there,
interchange them and insert one of the isolated neighbors missing $w$. All these
neighbors are interchangeable for deletion, and $w$ has at most one
edge to $D$. Otherwise put $w$ in a balanced coloring of $D$ minus
the given solo in place of a second such neighbor, and put both neighbors in the
target and $c$ in $H$. This finishes in all cases.

\subsection{Removing exceptional bicliques}

Keep the other accessible classes fixed. At a terminal $X$ (or $S$ for $a=1$), exchanges retain the original
movable vertices. A departure from $D$ into $X$ sees every other accessible class
and is immovable. Each surviving old member of $X$ has \emph{unchanged} degree to
$D$, since the departing vertex was solo and the insertion came from the
independent $X$. A nonlarge departure has at most $b+1$ neighbors in the new $D$.

Call a properly $b$-colored $B$ \emph{clean} if it contains no
exceptional biclique (no $K_{1,3}$ when $b=2$). A \emph{hard component} will mean $K_{b+1}$ for $b\ge3$, or at $b=2$
any odd cycle. All its edges are tight on the payer side, as are the edges of
each exceptional biclique. Every vertex on it sees each accessible class once, by
\eqref{access}. On a hard component all vertices are regular.
After an exchange, deleting the insertion leaves exactly the balanced
graph obtained by removing the departing solo. Thus any hard component
must contain the insertion. Each of its vertices is deletable, since
all one-vertex deletions on this component are isomorphic.

For a vertex $x$ of the target class let $f_x$ be a nonnegative
nondecreasing function on nonnegative integers, zero through $b+1$.
The choice $f_x\equiv0$ is allowed. At a near coloring put
\[
             \Phi(X,B)=\sum_{x\in X} f_x(d_B(x)).
\]
Use a nonempty family of maximum-access colorings in which $X$ is
terminal (or $X=S$ if $a=1$). We require closure under the following
changes whenever they yield a near coloring. Keep the other
accessible classes and the movable members of $X$, replacing some
immovable members of $X$ by nonlarge payers meeting every other
accessible class. The classes on the payer side may be recolored.
One may also require that a specified payer seeing two retained
movable members of $X$ stay on that side. No departure used below
can remove such a payer.

\begin{lemma}\label{clean}
In this family minimize $\Phi(X,B)$, then maximize the number of
large vertices in $B$, then minimize the number of exceptional
bicliques in $G[B]$. At the resulting coloring $B$ is clean and
no solo at $X$ has a large recipient.
\end{lemma}

\begin{proof}
Exchange a deletable solo for its recipient in $X$. Lemma~\ref{solo}
and the exclusion of the extreme case apply even when the payers
are temporarily uncolored. In the exchanges below the departing
solo is nonlarge, so it enters $X$ at zero cost. All other members
of $X$ retain their payer degrees. As soon as the payers can be
balanced we can compare the resulting near coloring with the one
chosen in the lemma.

In particular no large vertex can enter the payer set in this
process. Such an insertion could lie on no hard component, so the
payers would balance at their nondivisible order. The cost would
not increase and the number of large payers would increase.

Suppose $Q_0=K_{m,n}$ is exceptional, where $m\le b$ and $n=2b-m$.
Fix the shore of size $n$, choosing either shore if $m=n$.
Try each vertex of this shore as a first departure, starting each
trial at the chosen coloring. If a swap creates neither a hard
component nor an exceptional biclique, we can balance with fewer
exceptional bicliques, contradicting the third choice. Any new
obstruction must contain the nonlarge insertion $p$.

\begin{itemize}
\item For a hard component continue at each neighbor of $p$ on it. There are at least two choices.
\item For an exceptional biclique with $p$ of internal degree $j\le b$, continue
at each of the other $2b-j-1$ vertices on its shore. There are at least two, since
when $j=b$ here we have $b\ge3$.
\end{itemize}

Every proposed departure is nonlarge, deletable and solo. Thus
there are at least three choices at the start and at least two
on each continuation. We count how many of these trials can lead
to another obstruction.

Follow one branch of this exploration. As long as each obstruction
uses a fresh piece, its vertices other than the insertion form a
whole component of the original $G[B]$, and the next recipient
is an unused member of the original $X$. To prove both assertions
inductively, consider the first contact with an earlier piece.
The connected remnant of that piece must lie entirely in the new
saturated component.

A hard component leaves its regular insertion with internal
degree $b-1$. No subsequent insertion from the independent $X$
can restore the missing edge, so the remnant cannot be met.
A damaged biclique has $2b-1$ vertices, too many for a hard clique
when $b\ge3$. At $b=2$ its center has prescribed degree three,
excluding a hard cycle. Thus it can only be completed to a biclique.
The new insertion must join every vertex of the opposite shore,
since these are exactly the vertices deficient in their prescribed
degrees. Count this as a return to the old piece and end the branch.

An intact exceptional component has no room for an additional edge.
In a fresh obstruction all vertices other than the insertion are
therefore untouched original payers. No earlier departure sees one
of them, since all its then internal neighbors lay on the component
it left. Connectivity after removing the insertion and saturation
give the asserted original component. Each eligible departure there
has a unique current target neighbor, necessarily an unused member
of the original $X$. This closes the induction.

We now count across branches, identifying nodes by the original
component reached. Start the tree at $Q_0$.
On the first visit to a component, expand all its indicated choices
once. Count every later arrival there without expanding it, even
on another branch. A restoration counts against its original node,
including $Q_0$.

At a nonroot node the piece determines which vertices the insertion
must see. For $K_b$ it sees the whole clique, for a path of even
order the two ends, and for $K_{j,2b-j-1}$ the shore of size $j$. In the
last case $j$ is odd and the opposite shore has even size. At $b=2$
the three-vertex path has a center of prescribed degree three.
Fix a vertex required to see the insertion. It had exactly two
original neighbors in $X$, one becoming internal and one remaining
its unique target contact. Thus there are at most two possible
insertions. At $Q_0$ a fixed vertex of the opposite shore had only
one original neighbor in $X$, so at most one insertion can restore it.

An insertion and its destination piece determine the preceding
departure. The insertion's original neighbors in $B$ are exactly
the prescribed neighbors in the piece and that departure. Earlier
departures were solo while the insertion was still in $X$, and
earlier insertions are independent of it. In a restoration the
prescribed neighbors are again the same original vertices, since
we left the biclique on the insertion's shore. Each departure
is tried at just one node and only once there. Thus the bounds
on possible insertions count arrivals as well. With $N$
nodes there are at least $3+2(N-1)$ trials but at most $1+2(N-1)$ arrivals. This
proves cleanliness. Finally a solo at a large recipient would now be deletable,
giving a strict improvement by the first argument.
\end{proof}

\section{A surplus of two at a terminal class}\label{local}

Give each payer one unit to divide among its target neighbors.
This is the weight used in \cite[Lemma~18]{KK12}.
A regular center with $b+1$ solos would receive $b+1$ units, one
too many. Two nonadjacent solos may be able to enter the target
together. If $b$ of the solos form a clique at an immovable
regular center, we can remove them with the center, reducing
each local color class by one.
The point of the next construction is to preserve a move found in
the smaller graph when we put the clique back.

Take a coloring selected by Lemma~\ref{clean}. Start with $C=X$, $D=B$
and $q=s$. We call members of $C$ centers and mark the movable ones.
Use only the edges in $D$ and those between $C$ and $D$.
The target has $q$ members if full and $q-1$ if $a=1$.
At all stages we have
\begin{equation}\label{localbounds}
\begin{aligned}
 |D|&=bq+1,\\
 d_D(v)+d_C(v)&\le b+1+\epsilon_v &&(v\in D),\\
 d_D(c)&\le b+1+\epsilon_c &&(c\in C\text{ unmarked}).
\end{aligned}
\end{equation}
Initially subtract the $a-1$ contacts in other accessible classes.
All signs refer to degrees in $G$. Every edge, including each new
edge below, satisfies $\epsilon_u+\epsilon_v\le0$. As long as each
payer meets $C$ this gives $d_D(v)\le b+\epsilon_v$ and internal
Ore degree at most $2b$. A solo now refers to the current $C$.
We shall retain the original payer degree $d_x=d_B(x)$ of every
surviving center.

\subsection{Deleting a clique and lifting a coloring}\label{lift}

Let $c$ be an unmarked regular center of current payer degree $b+1$
with a clique $T$ of $b$ solos. Delete $T\cup\{c\}$ and decrease
$q$ by one. No surviving center loses a neighbor. Every vertex of
$T$ is nonlarge by adjacency to $c$. By \eqref{localbounds} each
member of the deleted clique has at most one neighbor outside it
in the local graph. Call this neighbor its \emph{port}.

Fix a proper $b$-coloring of $D$. If every port is present, join
two differently colored payer ports of $T$. Such ports exist since
$T$ uses every color. If all its ports had color $i$, the vertex of
$T$ of color $i$ would see its own color. At $b=2$ join the two
payer ports whenever both exist, even if $c$ has no port. In all
other cases with a missing port we need no edge. Retain an edge
already present. Each vertex of $T$ supplying a port had local
degree $b+1$ and hence was regular. Thus the two ports are nonlarge,
the sign inequality holds on their edge, no degree increases, and
the coloring restricts.

A new exceptional biclique would have to use the added edge.
Up to and including the first loss of a last contact with $C$,
nonincrease of internal degrees gives $d_D(v)\le b+\epsilon_v$.
Tightness forces both nonlarge ends of the added edge to be regular
of internal degree $b$. The only possibility is therefore $K_{b,b}$
with $b\ge3$ odd. Among the vertices of this copy, only the two
ends of the new edge could have lost an internal incidence, and
each lost exactly one. A third payer port must lie outside the copy.
Join it instead to the endpoint of different color. The copy minus
the proposed edge has no other edge to the rest, so the alternative
edge is a bridge. It cannot complete a $K_{b,b}$, and its nonlarge
ends again exclude an unbalanced exceptional biclique.

For the reverse operation use the $b+1$ \emph{local colors}, namely
the target color and the $b$ payer colors, once each on the removed
clique. Each vertex forbids at most its port's color. A missing port,
a port outside the local colors, or two differently colored ports
preclude a common prohibition. The lists thus have distinct
representatives by the following elementary matching argument. Starting at an unmatched list in a maximum partial
matching, follow allowed colors and then their matched lists.
A free color gives an augmentation. Otherwise the reached lists
outnumber their union of colors. Here every proper subfamily has
at least $b$ colors and the whole family has all $b+1$.

Lift in reverse order. The chosen port edge is present when it is
needed, and a removed clique sees no surviving center. Its members
can therefore be restored even if a mark has been exported. If a payer
first loses its last center contact in a deletion, its former internal
degree bound still holds by nonincrease. Hence the argument excluding
new exceptional components applies through this step and every single
deletion on the payer side still balances.

\subsection{Tests valid after any number of deletions}\label{prefix}

If a payer misses $C$, export a mark and use the payer in its place.
Balance the others and lift. This gives equality. The same holds for a solo at a mark,
exporting that mark. When $a=1$ omit the export and fill the original vacancy. In
the same way two nonadjacent solos $u,v$ at an unmarked center $c$ finish if
\begin{equation}\label{pair}
D^*=(D-\{u,v\})+c
\end{equation}
balances. Use the pair in place of $c$ and a mark, or in place of $c$ and the vacancy.

\paragraph{A large recipient.} Suppose $v$ is solo at a large unmarked center $c$.
Balance $D-v$ and put $v$ in place of $c$. The original
degree $d_B(c)=d_D(c)$ is at most $2b+1$. Equality would force all its neighbors
to be original solos by $d(c)\ge r+b$, already excluded. If $c$ misses a payer
color, use it. Otherwise some payer color has a unique neighbor $w$ of $c$, since
there are at most $2b-1$ remaining neighbors. Replace $w$ by $c$ and color $w$ in
a free color. Such a color exists by \eqref{localbounds}, since $w$ is low and the
new local degree of $w$ is bounded by its old local degree (the edge to $c$
changed roles). A free target color finishes by exporting a mark. A free payer
color gives a near coloring. Lift with all marks kept in that case. Every entrant
at the target meets the other accessible classes, and the old tree with leaf $X$
survives. All replacement members of $X$ are nonlarge and have at most
$b+1$ neighbors on the new payer side. This includes the restored clique members,
which met the other accessible classes before the reduction. Surviving old target
members do not gain any payer neighbor. A specified payer with two retained target
witnesses cannot
be a removed solo or the solo entering the target. Thus the cost
cannot increase and the number of large vertices in $B$ increases, a contradiction.

\paragraph{Keeping a move during restoration.} Let $b\ge3$. Record a surviving
payer when it sees at least $b$ vertices of the clique being removed. A move of an
unrecorded payer $w$ to the target can be preserved on lifting. Use common lists
for the two boundary colorings, before and after that move. At most $b-1$ lists
lose two colors. The lists have size at least $b-1$, and each subfamily of
size $b$ contains a list of size at least $b$. Thus all proper
subfamilies have enough colors. For the whole family, a color forbidden at every list by the
combined restrictions would be forbidden at every list in one of the
two colorings, since all occurrences of $w$ have the same two possible colors.
This proves the common lift by the list criterion, in reverse order.

Suppose an unrecorded solo $w$ at a regular $c$ with $d_D(c)=b+1$ has a nonadjacent
fellow solo $v$. Balance $D-v$. If $c$ sees every color it sees each once. Replace
$w$ by $c$ to obtain \eqref{pair}. Otherwise put $c$ in a free payer color and $v$
in the target in place of $c$. Retain the move of $w$ to the target, contradicting
maximum access after lifting. This test uses no lower bound on the internal degree
of $w$.

Inductively all recorded payers have internal degree at most one. A newly recorded
payer cannot see all of $T$ by colorability, so sees $c$ and $b-1$ members of $T$.
It is nonlarge. Before deletion its internal degree was at most $b-1$ if it had
another center neighbor. At a first record, if solo with internal degree $b$ it
was unrecorded and the test just given applies with the missed member of $T$. It
therefore loses $b-1$ internal edges from degree at most $b-1$ and regains at most
one. This induction only uses common lifts through earlier deletions.

\subsection{The count after the last deletion}

Continue until no indicated clique can be removed. Let $F$ consist
of the surviving centers with no solo in this final graph. It contains
all marks and all centers with $d_x\ge b+2$. In particular, a center
with so many neighbors could not have been deleted, and if unmarked
it is large by \eqref{localbounds}. The preceding tests apply also
with no deletions.

\begin{lemma}\label{count}
The case $a=1$ is impossible. For a full terminal $X$ in the
selected coloring,
\begin{equation}\label{surplus}
                 \sum_{x\in F}(d_x-2b)\ge2 .
\end{equation}
\end{lemma}

\begin{proof}
Divide one unit from each payer equally among its remaining center neighbors.
Every center receiving a solo is unmarked and nonlarge. A center of degree at most
$b$ receives at most $b$. A recipient of a solo with degree $b+1$ must be regular
and receives at most $b$ unless it has at least $b$ solos.

For $b\ge3$ those solos either give a deletion or contain a nonadjacent pair
$u,v$. In \eqref{pair} each remaining neighbor $w$ of $c$ is nonlarge. If it had a
second center neighbor, its internal degree was at most $b-1+\epsilon_w$.
Only a solo with $d_D(w)=b+\epsilon_w$ could exceed its bound
when the edge $wc$ becomes internal. Such a $w$ is unrecorded.
Indeed a regular $w$ has internal degree $b>1$. A low $w$ at its
first record would have seen at least $b-1$ deleted payers and
both the deleted center and $c$, giving
$b-1+2\le b+1+\epsilon_w$ by \eqref{localbounds}, which is impossible.
The common lift test with $v$ now forces $wv$ to be an edge. Thus
$w$ loses at least one edge as it gains $wc$, and in every case
$d_{D^*}(w)\le b+\epsilon_w$. The new $c$ has internal degree at most $b-1$.
All edges away from $c$ still have degree sum at most $2b$ by
$\epsilon_z+\epsilon_w\le0$ on each such edge $zw$. At $c$ the
sum is at most $2b-1$. No saturated exception can contain $c$,
and one avoiding $c$ would have occurred in the clean graph before
the change. Minimality at $b$ gives balance, a contradiction.

For $b=2$ the clean payer graph consists of paths and even cycles. The solos at a
regular degree-three center are independent after exhaustion. With just two, any
third neighbor has internal degree at most one by \eqref{localbounds}, so
\eqref{pair} balances. With three, remove all three and balance the rest, seeking
to put the neighbors of one removed solo on the same side. Then restore it on the
opposite side and put $c$ on their side. Zero or one neighbor poses no difficulty, nor do
two in one component by the old bipartition. If the neighbors lie
in different components, any path of even order can be reversed
freely. On a path of odd order a contact must be at an end, on
the larger side. Two such paths can favor the same side if there
are at least four paths of odd order. Failure for all three solos
would therefore require exactly two paths of odd order, each with
three edges to the removed set. Each path has only two ends
available, counting a singleton twice.

Thus a center with a solo receives at most $b$ and one without a
solo at most $d_x/2$. An unmarked center has $d_x\le2b$, since
$d_x=2b+1$ would have forced original solos at a large recipient.
For $a=1$ there are no marks, so $bq+1\le b(q-1)$, a contradiction.
For a full class we obtain
\[
 bq+1\le b(q-|F|)+\tfrac12\sum_{x\in F}d_x ,
\]
which gives \eqref{surplus}.
\end{proof}

In particular, for the set $M$ of marks and the number $m(x)$ of
other accessible classes missed by $x$,
\begin{equation}\label{markbound}
 2\le\sum_{x\in M}(d_x-2b)
 \le\sum_{x\in M}\bigl(m(x)+\epsilon_x-b+1\bigr).
\end{equation}
For the second inequality subtract $a-1-m(x)$ accessible neighbors.
This estimate holds at every full terminal class of every
maximum-access coloring. Fix the other accessible classes and the
exact set of marks and apply Lemma~\ref{clean} with zero costs.
A retained mark has the same payer degree throughout. Only $X$ and
$B$ change, and the mark misses both the old and the new members
of its own class. For nonzero costs we shall need \eqref{surplus}
itself, including the negative summands outside $M$.

\paragraph{Why the numerical bound alone is insufficient.} Both inequalities in
\eqref{markbound} can be sharp at every terminal class of a near
coloring of a connected graph that also has an equal coloring.
Let $3\le a\le b+1$, $r=a+b$. Take a complete bipartite graph
with shores $U,V$ of sizes $2a-1,2b+1$ and remove an edge $uv$,
$u\in U$. Take also an $a$-clique $P$ joined to an independent
$b$-set $Q$, and add the edge $pv$ for a vertex $p\in P$.
This edge satisfies the bound since $d(p)=r$ and $d(v)=2a-1\le r$.
All other edges satisfy it as well.

Take $\{u,p\}$ as the short class. Put pairs of $U-u$ with distinct
vertices of $P-p$ and a triple and pairs of $V$ with distinct vertices
of $Q$. The $b$ classes meeting $V$ are inaccessible, since $v$
meets the short class via $p$. The other full classes move directly
to the short class and have just two marks each, both with $2b+1$
payer neighbors. Both inequalities in \eqref{markbound} are equalities
for these classes. Yet we can pair $u$ with $v$, pair within what
remains of each shore, and append one vertex of $P\cup Q$ to each
pair, choosing a member of $Q$ at $\{u,v\}$.

\section{Exchanges in other classes}\label{requests}

We now have $a,b\ge2$. In the example just given, counting at one
class cannot distinguish a near coloring from the obstruction.
We shall keep a full terminal class $X$ as target and exchange
payers with members of another accessible class, called a
\emph{helper}. A payer leaving $B$ lowers the degrees of its
neighbors in $X$. Its replacement may raise other degrees there.
The purpose of the next three sections is to bound the total gain
by counting how often the same edge can end an exchange sequence.

Fix a full target $X$, a family of colorings and $h$ other accessible
names as helpers. We count the whole of each helper, $H^\circ=H$,
except when one fixed witness is omitted. Suppose each possible
$x\in X$ has at least $\gamma$ neighbors outside $B$ and the counted
parts of the helpers. Put
\[
  \eta=a-1-h-\gamma,\qquad k_x=d(x)-2b-\gamma .
\]
We use only $\eta\in\{0,1\}$. The parameter $\gamma$ is fixed before minimizing.
The distinction is whether we can account for all $a-1-h$ names
other than the target and the helpers, or must allow one exception.
At the minimum, writing $d_x=d_B(x)$, we have
\begin{equation}\label{helperbound}
    \sum_H d_{H^\circ}(x)\le 2b+k_x-d_x .
\end{equation}
Call $x$ \emph{active} if $k_x>\eta$. Thus when $\eta=0$, even
$k_x=1$ is active. We shall need $k_x$ runs per payer incidence
at an active vertex with positive marginal cost. The same $k_x$
bounds the number of helper incidences available to offset the loss
when $d_x=2b$.

Use the following costs in Lemma~\ref{clean}. At the chosen coloring
fix one exhaustive sequence of clique deletions defining $F$. All
exchanges start from the same unreduced coloring. Throughout,
$d_x$ refers to this coloring and $d_D(x)$ to the indicated current set.

\subsection{The cost of one incidence}

We use zero cost at inactive vertices. At an active vertex set $k=k_x$ and
\[
(\ell,L(k))=
 \begin{cases}
 (3,3k+4)& b=2,\\
 (b+2,(b-1)(2k+b))&b\ge3,
 \end{cases}
 \qquad
 f_x(D)=\frac{\binom{(D-\ell)_++1}{2}}{L(k)},\qquad t_+=\max(t,0).
\]
Set $f_x(-1)=0$. The saving on removing an incidence and the
cost of adding one are, respectively,
\[
 \lambda_x=f_x(d_x)-f_x(d_x-1),\qquad
 \mu_x=f_x(d_x+1)-f_x(d_x).
\]
Both vanish at inactive vertices. Otherwise they are
$(d_x-\ell)_+/L(k)$ and $(d_x+1-\ell)_+/L(k)$.
Both denominators are positive even at $k=1$.

The choice of threshold can be seen at $d_x=2b$. A comparison
of $k=k_x$ losses per payer incidence with at most $b$ gains per
helper incidence has sign given there by
\[
  2bk(2b-\ell)-bk(2b+1-\ell)=bk(2b-\ell-1).
\]
For $b\ge3$ we may take $\ell=b+2$ and avoid charging gains
at degree $b+1$. For $b=2$ this would give a negative value.
Taking $\ell=3$ restores equality, at the price of accounting for
a gain from three to four. This is the reason for the two-color
argument in \Sec{triangles}.

Put $\lambda(v)=\sum_{x\in N_X(v)}\lambda_x$ for $v\in B$. Every $v$ with
$\lambda(v)>0$ sees $X$ at least twice by Lemma~\ref{count} and its proof. Call
such a $v$ a root for the following exchanges. Write $t=d_B(v)$. An exchange
starts at a helper in which $v$ has exactly one neighbor. We call the choice of
this root and helper a request. Every request starts afresh from the selected
coloring. The degree estimate that will supply requests is
\begin{equation}\label{requestnumber}
\#\{\text{helpers hit just once by }v\}
            \ \ge\ h-\big(d(v)-a-1-t\big).
\end{equation}

Here a double contact at $X$ means at least two neighbors there.
The first $a+1$ accessible contacts and $t$ internal contacts
leave at most $d(v)-a-1-t$ helpers that can have an extra contact.
For each $x\in N_X(v)$ the right side of \eqref{requestnumber}
is at least
\[
          h-2r+d(x)+a+1+t=k_x-\eta+t .
\]
We use the same request for all the losses at its root.

\subsection{Paths that must survive}\label{exits}

A request at $H$ repeatedly exchanges a deletable solo from the
current payer set for its neighbor in $H$. Until the last step $X$
is unchanged. We need to export a movable recipient, to keep all
accessible classes accessible, and to retain a route out of $H$
avoiding $X$ if $H$ is full. We distinguish two cases.

\paragraph{A terminal helper.} Every other accessible name can reach $S$ avoiding $H$.
These paths remain available. A movable recipient in $H$ could
be exported by such a path and replaced by the solo, giving equality.
Thus all outgoing witnesses in $H$ stay. In particular $H$ retains
a path to $S$ avoiding $X$, by the original terminality of $X$.
Choose this path simple so that it never reenters $H$.

\paragraph{A helper at the only exit.} Let $\mathcal U$ be a group of full classes including $X$,
all able to reach $H$ using group arcs up to the last step.
For a full $H$ fix a path out of $H$ to $S$ through the outside,
and require the remaining outside classes to reach $S$ among
themselves. When $H=S$, use all the full accessible classes as
the group. Delete every last arc into $H$ for which no witness
misses the root $v$. Use the request only if every group name
can still reach $H$. Call this the \emph{path test}.

Choose a surviving path from each group name, with a last witness
missing $v$. Such a witness misses the old $H$ and the first arrival.
Later arrivals will miss all these last witnesses. In the usual
application the group names are terminal. We also allow a fixed
witness going directly to $S$ from a nonterminal name, when no
original payer solo in that name can be adjacent to the witness.

Suppose the recipient $p$ of the current solo can move outside
$\mathcal U\cup\{H\}$. Export $p$ there using the outside paths
and put the solo in its place. If $p$ can move to a group name $U$,
use the tested path from $U$ back to $H$. When $H$ is full, first
export its fixed outside witness, using $p$ itself if possible, in
which case the export alone suffices. Otherwise shift the tested
path, put $p$ in $U$, and put the arriving solo in $H$. The last
witness misses every arrival including this one. A full $H$ loses
two vertices and gains two. A short $H$ loses one and gains two.
In either case balance after deleting the solo gives equality.
This proves immovability and retains the fixed exit.

With these paths we can use the \emph{proof} of Lemma~\ref{solo}
even when other names cannot avoid $H$. In the extra-access
argument, first balance the payers minus the departing solo.
Only after completing a near coloring do we compare access.
The chosen paths into $H$ still work since their last witnesses
miss every arrival, including the present solo.
For a short helper the two nonadjacent solos take the place of the
recipient and the vacancy. At a displacement a free accessible
color gives a path to the vacancy. The extreme degree $2b+1$ at
an immovable recipient would require the arriving solo to have
degree $a$. The first arrival doubles at $X$ and each later arrival
comes from a hard component and is regular. Thus, once the witnesses
have been checked for the incoming solo, the exchange preserves all
payer contacts with the accessible classes.

\subsection{The sequence of exchanges}

Write $B_0$ and $H_0$ for the original payer set and helper. A
\emph{run} for a request at $H_0$ consists of ordered exchanges
\[
   (u_0,p_0),(u_1,p_1),\ldots,(u_j,p_j),\qquad u_0=v.
\]
The payer $u_i$ enters the helper and its unique neighbor $p_i$
there enters the payer set. Put $D_{-1}=B_0$. After exchange $i$
the payer set and the helper are respectively
\[
 D_i=(D_{i-1}-u_i)+p_i,\qquad
 (H_0-\{p_0,\ldots,p_i\})\cup\{u_0,\ldots,u_i\}.
\]
If $D_i$ has no hard component it balances at order $bs+1$, even
in the presence of an exceptional biclique. This is an
\emph{ordinary stop}. Otherwise the unique hard component $Q_i$
contains $p_i$, since $D_i-p_i$ balances. All vertices of $Q_i$
are deletable by symmetry. Unless the triangle rule of
\Sec{triangles} stops the run, choose the next departure
$u_{i+1}\in N_{Q_i}(p_i)$ missing $v$.

\begin{lemma}\label{fresh}
At a hard step the piece $Q_i-p_i$ is a component of $G[B_0-v]$
disjoint from the earlier pieces of this run. Whenever the rule
calls for continuation, at least $b-t$ distinct vertices of
$N_{Q_i}(p_i)$ qualify as $u_{i+1}$. Each has a unique current
helper neighbor in the unused part of $H_0$. Different choices
may have the same neighbor. Every arrival after the root misses
the original movable witnesses of each unchanged terminal class.
Every run terminates.
\end{lemma}

\begin{proof}
We prove the assertions together, checking the paths before
each exchange and using saturation afterwards.

\emph{Before exchange $i$.}
For $i=0$ the root is deletable by initial cleanliness. Terminality
of the helper or the path test in \Sec{exits} supplies the required
paths. For $i>0$ the preceding step gives a deletable $u_i$ with
its sole current helper neighbor $p_i$ in the unused part of $H_0$.
By saturation on $Q_{i-1}$, $u_i$ is regular and solo in each
unchanged accessible class. It was therefore solo there originally.
In an unchanged terminal class its unique neighbor was immovable
by initial cleanliness and Lemma~\ref{solo}. Thus $u_i$ misses
every original movable witness there. The additional fixed witness
allowed in \Sec{exits} is missed by its defining condition.
The tested last witnesses consequently miss $u_i$ as well as the
earlier arrivals.

We can now apply \Sec{exits} to this exchange. The recipient $p_i$
is immovable, the required exits survive, and every payer in $D_i$
meets each accessible class. In particular the internal Ore bound
holds on $D_i$.

\emph{After exchange $i$.}
Suppose $Q_i$ exists. For $j<i$ the remnant
$R_j=Q_j-u_{j+1}$ is connected, and the regular vertex $p_j$
has lost a neighbor in it. No later insertion can replace that
neighbor, since all insertions belong to the independent set $H_0$.
At a first meeting with $R_j$ the entire remnant would still be
present. Indeed every intervening insertion was on a hard component
and could not even attach to $R_j$ without meeting it, and every
intervening departure was from such a component. Thus $Q_i$ would
contain $p_j$ with internal degree at most $b-1$, contrary to
saturation.

It follows that $Q_i-p_i$ consists of original payers. It is
connected, being a clique or a path. No earlier departure other
than $v$ could have met it. At the time of that departure these
vertices were still payers and all the departing vertex's payer
neighbors lay in its own hard component. Any other edge out of
$Q_i-p_i$ in $B_0-v$ would still be present, contradicting
saturation. This proves the component assertion, including for $i=0$.

If we continue, $p_0$ was regular, so its neighbor $v$ is nonlarge.
As $v$ doubles at $X$, we have $t\le b-1$. Of the $b$ neighbors
of $p_i$ in $Q_i$ at most $t$ see $v$. Each of the others misses
all earlier departures and has, by saturation, exactly one neighbor
in the current helper. This neighbor is an unused member of $H_0$,
as required for the next exchange. Each exchange uses up one such
member, proving termination.
\end{proof}

For $t>0$ take one run per admissible request. For $t=0$ take two.
If the first exchange stops, count that history twice. Otherwise
choose distinct departing vertices $u_1$ for the two continuations,
possible since $b\ge2$. They distinguish the histories even when
their next recipients coincide.

\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=.94cm,y=1cm,
pt/.style={circle,draw=ink,fill=white,inner sep=1pt,minimum size=5.3mm,font=\small},
ins/.style={pt,draw=deep,fill=deep!9},
ed/.style={draw=ink,line width=.75pt},new/.style={draw=deep,line width=1pt,densely dashed}]
\foreach \i/\name in {0/{D_0},1/{D_1},2/{D_2}}{
\begin{scope}[xshift=4.43*\i cm]
\node[font=\small] at (1.80,2.14) {$\name$};
\node[ins] (p) at (.80,.70) {$p_0$};
\node[pt] (w) at (.01,-.02) {$w$};
\node[pt] (x) at (1.59,-.02) {$x$};
\node[pt] (y) at (2.13,1.44) {$y$};
\node[pt] (z) at (3.64,1.44) {$z$};
\draw[ed] (p)--(w)--(x)--(p) (y)--(z);
\ifnum\i=0
\node[pt] (u) at (.8,1.44) {$u_1$};
\draw[ed] (u)--(w) (u)--(p) (u)--(x);
\else
\node[ins] (q) at (2.88,.70) {$p_1$};
\draw[ed] (y)--(q)--(z);
\fi
\ifnum\i<2
\node[pt] (v) at (2.88,-.02) {$u_2$};
\draw[ed] (v)--(y) (v)--(z);
\ifnum\i=1
\draw[ed] (v)--(q);
\fi
\else
\node[ins] (r) at (.01,1.37) {$p_2$};
\draw[new] (r)--(w);
\fi
\end{scope}}
\draw[gray!55] (4.17,-.30)--(4.17,1.78) (8.89,-.30)--(8.89,1.78);
\end{tikzpicture}
\caption{Internal edges for $b=3$, with insertions shaded. In $D_0$
and $D_1$ the two successive copies of $K_4$ use disjoint pieces.
The last insertion $p_2$ may attach to $w$ in the first damaged
piece. It cannot restore the lost edge at $p_0$, since both
insertions came from the same independent class.}\label{fig:pieces}
\end{figure}

\subsection{The effect of an ordinary stop}\label{ordinary}

Call $p_i$ \emph{intermediate} if the next exchange leaves
its hard component. It is regular with a single target contact.
We first show that it is deletable in the final payer graph.

If the last insertion creates no exceptional biclique, the payer
side is clean and every deletion balances. In this case the last
insertion may attach to an earlier piece, as in Figure~\ref{fig:pieces}. If there
is an exceptional biclique, it contains the last insertion, since
the initial payer graph was clean and each earlier insertion was
regular on a hard component and then deficient. Now saturation
again forces separation. A biclique meeting $R_i$ must contain
$p_i$ with internal degree $b$, just as in Lemma~\ref{fresh}.
Hence the $R_i$ are separate components in this case.

On deleting $p_i$ its piece leaves $K_{b-1}$ or a path of odd
order. Set this part and the exceptional biclique aside. The
remainder has order $1\bmod b$ and balances. The part has one
short color, which we choose different from the long color of the
remainder. Together they have deviations $-1,+1$ from equality.
Use the triple of the biclique at the short color and its singleton
at the long color. This proves deletability.

We require $X$ to be terminal at the near conclusion of each run.
Its verification is given with each family below. By Lemma~\ref{solo} the
target neighbor of an intermediate insertion is then immovable
and, being adjacent to a regular vertex, has final payer degree
at most $b+1$. Its final cost vanishes. Conversely, every departure
after the root was originally solo at $X$. Its target neighbor had
zero initial cost by Lemma~\ref{clean} and immovability.

Suppose the final insertion $z$ has a single target neighbor $x$.
It is deletable, since it belongs to the exceptional biclique if
one is present. Thus $x$ is immovable. If nonlarge it has zero
final cost. If large, exchange $z$ for $x$ in the target by Lemma~\ref{solo}
and the extreme-degree argument in \Sec{selection}. This puts a low
vertex of zero cost in $X$ and leaves the payer degrees of the other
target members unchanged. No hard component can contain the large
insertion, so we can balance the payer side. The change is one of
those allowed in Lemma~\ref{clean}. In either case the loss at $v$ is strictly
positive and there is no positive gain elsewhere, contrary to
minimality. Indeed a site of final cost zero pays at least its first
downward increment if hit by $v$. Consequently an ordinary stop has
at least two target contacts and the final payer graph is clean.

\section{The triangle rule for two colors}\label{triangles}

For $b\ge3$ a positive $\mu_x$ requires $d_x\ge b+2$, so $x\in F$.
For $b=2$ a single extra neighbor at degree three already has
positive cost. We show that no vertex of this degree outside $F$ makes
a positive net contribution.

There are two payer graphs to keep track of. The deletions defining
$F$ take place in the original graph on $B_0$, with edges added as
in \Sec{lift}. We call these deletions \emph{prescribed}. At an
ordinary stop we shall repeat them on the final payer graph.
Each prescribed deletion removes a regular center $c$ and two
adjacent payer solos $u,u'$ at $c$. Since the payer degree of a
surviving center is preserved, $d_c=3$. The root $v$ survives
every prescribed deletion. It meets a center of payer degree at
least four, which is never deleted, and so cannot be solo at a
deleted center.

\subsection{First contact with a prescribed pair}

Consider a hard cycle with insertion $p$ whose path after removal
of $p$ meets a prescribed pair. That path is a whole component of
$B_0-v$ by Lemma~\ref{fresh}. Take the earliest prescribed pair
meeting the path, in the order of the target deletions. Its edge
$uu'$ is original. Indeed a nonoriginal edge expands to an original
path with only earlier deleted payers internally. Since $v$ is
never deleted, the first internal vertex would already be on this
component of $B_0-v$. This contradicts earliest choice. Hence the
path contains both $u,u'$. Neither belongs to a previously changed
pair, by separation. Both are original solos at $c$, since $X$ has
not changed and every vertex on the cycle has just one contact
there.

The center $c$ still meets the changed helper. Otherwise move it
there, using the retained path out of a full helper avoiding $X$,
and replace it in $X$ by $u$, balancing after deleting $u$. This
gives equality. The originally immovable $c$ still meets the
other $a-2$ accessible classes outside the helper and target.
Since $d(c)=r=a+2$, it has at most three current payer neighbors.

\paragraph{A third solo.} A third current solo at $c$ must be adjacent to both $u,u'$.
For suppose it misses $u$. Balance after deleting $u$. If $c$ meets
both payer colors, it meets each once. Replace the third solo by
$c$ in its color, put both solos in $X$ for $c$ and an exported
witness, and obtain equality. If $c$ misses a payer color, put it
there and $u$ in $X$ for $c$. The third solo now gives extra access in this completed near
coloring. We never compare accessibility on the uncolored hard cycle.

Here is the path check for these operations while the hard cycle is
still present. In the two-entrant operation export from $X$ by a
path avoiding a terminal helper, or by a tested path followed when
necessary by the fixed outside path. In the one-entrant operation
we also need paths into $X$. Every original group arc into $X$
from an unchanged terminal name survives, since $u$ was originally
solo there and so misses its movable witnesses. The first step
out of $X$ survives because $c$ was originally immovable. With a
terminal helper use paths avoiding it and its own retained path
avoiding $X$. With a tested helper use the chosen group paths.
The fixed outside routes in the applications below never need to
enter $X$. These same facts justify the replacement of $c$ by $u$
in the next argument. An original third solo at $c$ is impossible
by Lemma~\ref{solo} and bipartiteness of $G[B_0]$.

\subsection{Continuing or stopping}

If $p$ sees $c$, then $p$ is a third solo. It must be adjacent to
$u$ and $u'$, so the cycle is the triangle $puu'$. Continue through
either neighbor missing $v$, say $u$. Its only original payer
neighbor was $u'$, since the component of $B_0-v$ is $uu'$.
The only possible additional old payer neighbor of $u'$ is $v$.
Record the substitution in Figure~\ref{fig:triangle}(a)
\[
                            uu'\ \longmapsto\ pu' .
\]
Removing $u$ leaves the isolated edge $pu'$ with both ends solo
at $c$. No subsequent hard component meets it. The final ordinary
insertion, even if it is the very next insertion, may attach to
$u'$ but cannot destroy the edge. Since $u$ was pendant in the
original payer graph, deletion of $uu'$ could never have joined
two external payer ports.

In fact a run has at most $2-t$ substitutions. Here $t\le2$
since the original payer graph is clean. At a substitution $c$ was
immovable and regular, with three original payer neighbors. Its only
original neighbor in $H_0$ was therefore $p$. Yet $c$ still meets
the helper after $p$ leaves. No nonroot departure can give this
contact, since it would be a third original solo at $c$. Thus $v$
sees $c$. Distinct substitutions use distinct prescribed centers.
Once we continue, $p_0$ is regular, so $d_X(v)\le3-t$. One of these
contacts is at a center of original payer degree at least four,
which proves the bound.

\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,
 vt/.style={circle,draw=ink,line width=.7pt,fill=white,inner sep=1pt,minimum size=5.2mm,font=\small},
 ac/.style={vt,fill=deep!10,draw=deep},edge/.style={draw=ink,line width=.8pt},
 mov/.style={->,>=Stealth,thick,draw=deep}]
\foreach \x/\t in {0/{(a) Continue},5.9/{(b) Stop at the triangle}}{
 \begin{scope}[xshift=\x cm]
 \node[font=\small] at (2.4,2.13) {\t};
 \node[ac] (c) at (.62,1.44) {$c$};
 \node[vt] (u) at (0,.36) {$u$};
 \node[vt] (w) at (1.24,.36) {$u'$};
 \node[vt] (p) at (.62,-.68) {$p$};
 \draw[edge] (u)--(w)--(p)--(u);
 \draw[edge,densely dashed] (u)--(c)--(w);
 \draw[mov] (1.76,.36)--(2.66,.36);
 \ifdim \x pt=0pt
  \draw[edge,densely dashed] (c)--(p);
  \node[ac] (d) at (3.85,1.44) {$c$};
  \node[vt] (a) at (3.25,.36) {$p$};
  \node[vt] (b) at (4.45,.36) {$u'$};
  \draw[edge,densely dashed] (a)--(d)--(b);
  \draw[edge] (a)--(b);
  \node[font=\small] at (3.85,-.68) {$u\in H$};
 \else
  \node[ac] (d) at (3.85,1.44) {$u$};
  \node[vt] (a) at (2.98,.36) {$p$};
  \node[vt] (b) at (3.85,.36) {$u'$};
  \node[vt] (e) at (4.72,.36) {$c$};
  \draw[edge,densely dashed] (a)--(d)--(b) (d)--(e);
  \draw[edge] (a)--(b)--(e);
  \node[font=\small] at (3.85,-.68) {$u\in X$};
 \fi
 \end{scope}
}
\end{tikzpicture}
\caption{Two outcomes at the prescribed pair $uu'$. Solid edges are
on the payer side and dashed edges go to the target. In (a) the pair
$pu'$ replaces $uu'$ in the deletion sequence. In (b) the extra target
neighbor of $p$ is $u$, at which the cost is zero. The diagram shows the edges among the four indicated vertices.}\label{fig:triangle}
\end{figure}

Suppose now that $p$ misses $c$. Exchange $u$ for $c$ at the target,
choosing the notation so that $u$ misses $p$ if the cycle has
length greater than three. After removal of $u$ the cycle is a
path. On it $c$ sees only $u'$, since any other contact there would
be a third original solo. Off it $c$ has at most one further
contact. Inserting $c$ therefore creates no cycle. Every payer
losing its only target contact sees $u$ instead, by the third-solo
argument. Hence the internal Ore bound four holds and the bipartite
side balances at its odd order. It is clean. A new star would
contain $c$ or $p$, impossible since these regular vertices would
have to have internal degree two on a saturated component. An old
star cannot persist from the initially clean graph, and every
earlier insertion is regular as well.

The entrant $u$ is regular and meets every other accessible name.
It has zero cost. Earlier insertions miss $u$ by separation.
None saw $c$, since each would be a third solo nonadjacent to the
pair. They remain solo at $X$ and have zero final cost at their
recipients by cleanliness and terminality. On a longer cycle $p$
also remains solo, so the strict loss at the root contradicts
minimality.

In Figure~\ref{fig:triangle}(b), $p$ has acquired $u$ as a second target neighbor.
Let $x$ be its sole old target neighbor. If $x$ missed the changed
helper just before this extra exchange, we could send $x$ there
and put $p$ in $X$, balancing after deletion of $p$. Since $p$ is
regular, $x$ is nonlarge. If originally immovable, $x$ still meets
all other accessible classes, so its final payer degree is at most
$b+1$ and its cost is zero. The only possible gain is at an original mark $x\in F$,
through the original edge $px$. Stop here. We call this a
\emph{triangle stop}. The new edge to the target member $u$
carries no charge.

\subsection{Replaying the deletions at an ordinary stop}\label{replay}

Let $z$ be the last insertion. By \Sec{ordinary} the final payer
graph is clean and $z$ has at least two neighbors in the original
target $X$, which is unchanged. We repeat the prescribed deletions
in order, replacing $uu'$ by $pu'$ at each recorded substitution.

\emph{The induction.}
After the first $j$ deletions the two reductions have the same
undeleted target. Every original payer present in both graphs has the same
neighbors in this target. Each substituted pair still to be deleted
has its recorded edge and its sole contact at the prescribed center.
For each other pair still to be deleted, trace its edge back
to step $j$ of the original reduction by undoing the intervening
shortenings in reverse order. We claim that the resulting path is
present after step $j$ of the replay.
Only these paths must survive. The replay graph may have extra
edges. We also maintain the degree bounds and the validity of lifting
through the replay prefix.

For $j=0$, expand all the way
back to $G[B_0]$. Undoing a shortening replaces one edge by a
three-edge path through the two vertices deleted together.
Consequently the internal vertices occur in whole prescribed pairs.
The root and departures from pieces disjoint from prescribed pairs
are never among them. On a cycle meeting a prescribed pair, the only
way to continue was the recorded substitution on that pair. Such a
pair cannot be internal to the expanded path, since one original end
had degree one. Nor can an end of a later nonoriginal prescribed
edge be a substituted end, since each payer occurs in just one pair
and a substituted pair has its own original edge. Thus all vertices
and edges required at the outset survive. The replacement edges
themselves were verified when the substitutions were recorded.

Suppose the assertions hold after $j$ deletions. The next pair edge
is present and its ends are solo at the prescribed center $c$,
by the contact assertion. If a payer misses the remaining target,
export the retained target witness, insert the payer, balance
after its deletion and lift the prefix. If $c$ has become movable,
export $c$ and insert one of its two solos in the same way. Either
operation gives equality. Thus the regular center $c$ meets all
other accessible classes and has two or three current payer
neighbors. With only two, its missing port enlarges its list in
the lift of \Sec{lift}.

Delete the triangle. Whenever both payer ports exist, join them
even if $c$ has no port, retaining their edge if already present.
The two suppliers then have local degree three and are regular
by the signed bound and adjacency to $c$. The ports are nonlarge
and have opposite colors in the current bipartition. Thus the
sign bound persists, the graph remains bipartite, and no payer
degree increases. Thus the maximum internal degree stays at most
two, excluding a new $K_{1,3}$. Each required shortening has both its links
by the path assertion at the preceding prefix. Joining the ports
contracts exactly that segment of every path using it. Extra
ports in the replay may require extra edges, but cannot destroy
a required edge. The contact assertion restricts to the remaining
target, and the new step lifts by \Sec{lift}. This proves the assertions
at step $j+1$.

\emph{The gain at degree three.}
No earlier deleted payer met a later center. Thus the payer degree
of each prescribed center at its replay step equals its payer degree
at the ordinary stop, and is at most three.
Now let $x\notin F$ survive the prescribed deletions with $d_x=3$.
It had a residual solo and was unmarked. It was regular by
\eqref{localbounds} and the large-recipient test of \Sec{prefix}.
If a residual solo remains, the same export and lift show that $x$
is immovable, so again its final payer degree is at most three.

Otherwise $x$ lost an original payer neighbor. A residual solo at
$x$ could not be the root, which still sees a surviving center of
degree at least four. A departure on a hard cycle costs $x$ one
incidence, offsetting any gain from $z$. If $x$ gains an intermediate
insertion, its final cost is zero by \Sec{ordinary}. This proves the
claimed absence of a net gain outside $F$.

\section{Counting the ends of the exchanges}\label{capacity}

The comparison is between near colorings. In each application
we specify the target name, the allowed changes of the accessible
classes, the helper names and the costs before applying
Lemma~\ref{clean}. We then choose one deletion sequence defining
$F$ at the minimizer. All requests start independently at that
same unreduced coloring. Intermediate payer sets need not even
be colorable. What must be checked in each application is that
the resulting near coloring belongs to the chosen family.

For a run with root $v$ and last insertion $z$, minimality gives
\begin{equation}\label{loss}
                 \lambda(v)\le\sum_{x\in F\cap N_X(z)}\mu_x ,
\end{equation}
where $X$ on the right is the original target. Indeed the
intermediate departures were solo at vertices of zero initial cost,
and the intermediate insertions have recipients of zero final cost.
A root loss at a site of zero final cost is fully paid. At the
remaining sites only $z$ can give a gain. If a root loss and that
gain occur at the same site, use $\lambda_x\le\mu_x$. For two
colors \Sec{triangles} excludes a positive net gain at degree three
outside $F$, and the only possible gain at a triangle stop uses
the original target contact of $z$.

\begin{lemma}\label{cap}
Fix a helper $H_0$ and $z\in H_0$. The last ordered edge $(u,z)$
determines the history of exchanges. At most $b$ runs end at $z$,
counting a duplicated first stop twice. If one ends there by the
triangle rule, there is at most one distinct last edge and at most
two counted arrivals.
\end{lemma}

\begin{proof}
\emph{Recovering the history.}
Read the last edge $(u,z)$ in the original coloring. If
$d_X(u)\ge2$, then $u$ is the root. Otherwise $u$ was a
continuation and has precisely two neighbors in $H_0$. One is $z$,
its sole unused neighbor. The other is the preceding insertion
$p$, adjacent to $u$ on the preceding hard component. No earlier
insertion could see $u$ by the separation in Lemma~\ref{fresh}.

We can recover the piece left by deleting $p$ from that component
without yet knowing the root.
\begin{itemize}
\item For $b\ge3$ the piece is the clique consisting of $u$ and its
$b-1$ original payer neighbors, since $u$ missed the root.
\item For $b=2$ start along the unique original payer edge at $u$.
Each interior vertex of the old path already used both payer edges
on the cycle. At the far end the only possible further original
payer neighbor is the root. Stop at the end of the path or just
before a vertex with at least two original target contacts.
This also recovers a path on two vertices.
\end{itemize}
In this piece $p$ saw the whole clique or the two ends of the path.
It has exactly one further neighbor in $B_0$, the preceding
departure $w$. Indeed saturation accounts for all payers present
when $p$ entered, and earlier departures were solo while $p$ was
still in the helper. Thus $(u,z)$ recovers $(w,p)$. Repeating
until the first departure with multiple original target contacts
recovers the ordered exchanges back to the root. Auxiliary paths
and balanced colorings do not index further histories. A doubled
first stop is a multiplicity on one history.

\emph{Ordinary endpoints.}
The recipient $z$ was immovable just before insertion and doubles
at $X$. Its $a-2$ contacts in the other accessible classes and
two in $X$ are original. If $d(z)\le r$, at most $r-a=b$ original
payer edges remain. If $z$ is large, only roots can arrive there,
since all later departures are regular. Distinct such roots are
pairwise adjacent by Lemma~\ref{solo} at the initial exchange,
using the successful path test for the chosen root when required.
A clique in the original $B_0$ has size at most $b$.

\emph{Triangle endpoints.}
At a triangle stop the regular insertion $p$ has precisely three
original payer neighbors, its departure partner and the prescribed
pair $u,u'$. Take either ordering $(e,e')$ of this pair. Both are
original target solos, so neither can be the root $v'$ of a
competing run. In particular $ee'$ is an edge of $G[B_0-v']$.
If $(e,p)$ were the last edge of that run, $e$ would have to
leave a hard cycle. Lemma~\ref{fresh} puts $e'$ in the very same
piece. After $e$ leaves, the edge $pe'$ joins $p$ to the connected
remnant containing the deficient preceding insertion. Thus $p$
cannot lie on a new hard component. This would be an ordinary
stop with only one original target contact, excluded in
\Sec{ordinary}. Both orderings being excluded, only the third
edge can end a run at $p$.

\emph{Multiplicity.}
A duplicated first stop from a root $v$ isolated in $B_0$ cannot
share its endpoint with a different history. In that history $v$
could never be a later departure, since it doubles at $X$, and the
same root and helper would give the very same first stop. Thus $v$
would remain a solo at the endpoint and miss the competing last
departure, contrary to Lemma~\ref{solo} with the paths of the
competing run. Two different first continuations have different
last edges by recovery. The ordinary bound is therefore $b$ even
with multiplicity, and the triangle bound is two.
\end{proof}

\subsection{The comparison}

Here is the condition on the choice of requests. Whenever
$\lambda_x>0$, each payer adjacent to $x$ must start at least
$k_x$ counted runs. A run serves all the losses at its root.
Thus when several neighbors impose lower bounds, we need only
meet the largest one.

Sum \eqref{loss} over the runs. On the left, the edges at $x$ give
at least $k_xd_x\lambda_x$. On the right a counted helper edge
at $x$ contributes at most $b\mu_x$ by Lemma~\ref{cap}. An excluded
helper witness remains movable and cannot enter the payer set.
Since $\lambda_x>0$ implies $x\in F$, \eqref{helperbound} gives
\begin{equation}\label{cost}
  \sum_{\substack{x\in F\\k_x>\eta}} P_x\le0,\qquad
  P_x=k_xd_x\lambda_x-b(2b+k_x-d_x)\mu_x .
\end{equation}
For $k=k_x$ and $u=d_x-2b$ with $d_x\ge\ell$, the numerator is
$k(2b+u)(2b+u-\ell)-b(k-u)(2b+u+1-\ell)$.
The denominator $L(k)$ was chosen to be its linear coefficient, so
\begin{equation}\label{polynomial}
 L(k)(P_x-u)=
 \begin{cases}
   (k+2)u^2 & b=2,\\
   bk(b-3)+(k+b)u^2 & b\ge3 .
 \end{cases}
\end{equation}
Below $\ell$ we have $P_x=0$ and $u<0$. Hence $P_x\ge d_x-2b$
at every active site, strictly if $d_x>2b$. The active sites in
$F$ contribute at most zero to \eqref{surplus}. The inactive ones
must therefore contribute at least two. Since $d_x\le2b+k_x$,
this is impossible for $\eta=0$. For $\eta=1$ it requires at
least two sites with $k_x=1$ and $d_x=2b+1$.

\paragraph{How many requests must be used?}
Call a helper \emph{available} at $v$ if it contains exactly one
neighbor of $v$, before any path test. Fix a neighbor $x$ with
$\lambda_x>0$. By \eqref{requestnumber} at least $k_x-\eta+t$
helpers are available. For $\eta=1$ we use all of them. For
$\eta=0$ we may omit one. Either way, when $t\ge1$ this gives
at least $k_x$ runs. When $t=0$ each used helper supplies two runs,
and $2(k_x-1)\ge k_x$ for $k_x\ge2$.

There is just one case in which we must justify using the helper
we would otherwise omit. Here $\eta=0$, $k_x=1$, $t=0$ and only
one helper is available. The root meets $X$ at least twice and
each of the other $h-1$ helpers at least twice. Thus
\begin{equation}\label{lone}
  a+h\le d(v)\le 2r-d(x)=2a-\gamma-1=a+h .
\end{equation}
All these counts are exact. In particular $v$ misses every vertex
of degree greater than $2r-a-h$. In the next two sections this
will leave the needed paths to the vacancy.

\section{Direct moves and the size of the bottom group}\label{direct}

Let $d$ be the least number of children of a bottom parent over
all maximum-access near colorings of $G$. Every nonterminal full
accessible class dominates at least $d$ other classes. From now on,
when discussing paths and helpers, a full class means a full
\emph{accessible} class.

Table~\ref{families} records the choices in \eqref{cost}. A fixed
class retains all its members. A fixed witness stays in its class
and retains the indicated move.

\begin{table}[ht]
\centering\small
\caption{Data fixed before minimizing at $X$. Here $g$ is the group
size in Lemma~\ref{witness}, $f=a-d-1$ and $k_x=d(x)-2b-\gamma$.}\label{families}
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lccc>{\raggedright\arraybackslash}p{2.43in}@{}}
\toprule
Application & $h$ & $\gamma$ & $\eta$ & Restrictions\\
\midrule
Lemma~\ref{witness} & $g-1$ & $a-g-1$ & $1$ &
Outside classes and exact witness sets to $P$\\[3pt]
Proposition~\ref{bottom} & $d+1$ & $f-1$ & $0$ &
Remaining outside classes, both exit witnesses and the contact bound\\[3pt]
Lemma~\ref{three} & $2$ & $0$ & $0$ &
The witness $w$ from $T$ to $S$\\[3pt]
Proposition~\ref{paired} & $a-1$ & $0$ & $0$ &
Openness\\[3pt]
Lemma~\ref{shift} and \Sec{reserve} & $a-2$ & $0$ & $1$ &
Short class, exact witnesses and the specified payer\\
\bottomrule
\end{tabular}
\end{table}

First keep one exit $P$ fixed. At a minimum we find witnesses
missing entire classes. In the starting coloring we can infer
nonadjacency only to vertices fixed throughout.

\begin{lemma}\label{witness}
In a maximum-access coloring let $\mathcal G$ consist of $g\ge1$
full classes. Suppose the outside accessible classes reach $S$ among
themselves and each group member meets every outside class except
possibly a designated $P$. Suppose the group classes are terminal
and remain so under all maximum-access changes within the group and
$B$ preserving the outside classes, the required outside contacts
and, in each group class, the exact set of witnesses to $P$.
Then each $X\in\mathcal G$ contains at least two vertices of degree
\begin{equation}\label{wdegree}
2b+a-g
\end{equation}
that miss $P$ and all witnesses to $P$ in the other group classes.
\end{lemma}

\begin{proof}
Fix $X$ as target. In the family just specified take the other
group classes as helpers and take $\gamma=a-g-1$, counting a contact
in each outside class except $P$. Thus $\eta=1$. Use every
available helper, all of which are terminal. Members newly admitted into the group in the selection
at $X$ meet each outside class. The same holds in ordinary helper exchanges.
Indeed the departure comes from the payer side and meets every unchanged name.
Original witnesses missing $P$ cannot leave, being movable. Thus all the
stipulated witnesses and the other outside contacts are retained. For the extra
interchange at $X$ at two colors, the entrant was originally solo in each
unchanged group name by saturation. It misses their movable witnesses by initial
cleanliness. Thus paths avoiding the helper still work. The removed center
was originally immovable and all new group members meet $P$.
No outside name needs to enter the group. The helper retains a path avoiding $X$.
In the ordinary last-solo test if a large recipient is replaced in $X$, at the
near conclusion before that replacement $X$ is terminal by hypothesis. The other
names can use paths avoiding $X$. This verifies the family and access conditions
above.

By \eqref{surplus}, \eqref{cost} and \eqref{polynomial}, there are at least two
units of positive contribution at inactive sites. Such a site has $d_x=2b+1$ and
$k_x=1$, so it meets the $a-g-1$ required outside classes once each and misses
both $P$ and every other group class. These vertices and all the other group
witnesses to $P$ were fixed in their original classes. This proves the lemma in
the starting coloring. When there are no helpers the same argument works because
\eqref{requestnumber} then precludes any root.
\end{proof}

For a group of $d$ children of a realizing bottom parent $P$, all hypotheses hold,
since a nonterminal group member could dominate at most $d-1$ names. Also, any
subgroup with no moves to the rest of the group and with the same outside exit $P$
can use the lemma. The omitted names have direct moves to $P$ by the first
application. More generally we use this reasoning whenever the same terminality
and outside paths are available.

\subsection{Two possible outside exits}

\begin{proposition}\label{bottom}
The minimum number of children of a bottom parent satisfies
\begin{equation}\label{bottomsize}
                             d\ge a-2 .
\end{equation}
\end{proposition}

\begin{proof}
Suppose $f=a-d-1\ge2$. Take a realizing group $\mathcal G$ with its bottom parent
$P$. On the outside take a tree with $P$ a leaf. If there is a second leaf $J$,
retain fixed exit witnesses of both $P,J$ into the remaining outside. Otherwise
shift the last arc $Q\to S$ of the path with witness $w$, as in
Section~\ref{shores}. Here $Q\ne P$. Let $J$ be the enlarged former $S$ and keep
$w$ as its reverse witness. Keep also the exit of $P$ along the shortened path. In
this second case exclude $w$ from the counted part of $J$.

Fix the $f-1$ outside names other than $P,J$ in their present state, and the two
indicated exits with their witnesses. Require each group member to have at least
$f-1$ contacts in the fixed outside together with the excluded witness, if any.
Initially this holds since the original group met every original outside class
except possibly $P$. Newly admitted group members meet every fixed outside name.
The group stays terminal since each member could dominate only other members. At
most one of $P,J$ can be nonterminal, since it would have to dominate all $d$
group names. In this event the group has no outside exit except that name and the
other exits are fixed outside. Lemma~\ref{witness} applies to the group with this sole exit,
by size and the outside paths.

Fix a group target $X$ and take the other $d-1$ group names
and $P,J$ as helpers. Use $\gamma=f-1$, counting the protected contacts
outside $B$ and the counted parts of the helpers. Thus $h=d+1$
and $\eta=0$. Select a coloring by Lemma~\ref{clean}.

Use every available terminal helper. A nonterminal helper is
needed only if it is the sole available helper in \eqref{lone}.
In this case call it $H$. It is the only exit of the group, and $d(v)=a+d+1$.
By Lemma~\ref{witness} every group class has direct witnesses
to $H$ of degree $2b+a-d$. Their degrees sum with $d(v)$ to
$2r+1$. Hence all these witnesses miss $v$ and the request at
$H$ passes the path test.

For a terminal helper, group names other than the helper can use
paths avoiding it until they leave the group. For a nonterminal
helper use the direct paths just found. In the extra two-color
interchange, required arcs into $X$ from the other group names
survive by \Sec{triangles}. The removed center was immovable.
The fixed exits of $P,J$ lead into unchanged classes and their
witnesses cannot be exchanged. New group members meet every fixed
outside class. At a near conclusion the group stays terminal by
the bound on descendants. These conditions persist on replacing
a final large solo recipient at $X$. The comparison of
\Sec{capacity} now contradicts \eqref{surplus} since $\eta=0$.
\end{proof}

\section{Using the short class}\label{short}

Call a maximum-access coloring \emph{open} when at least two full
accessible classes point directly to $S$. If $a=2$, require just the
single full class to do so. In an open coloring all full accessible
classes are terminal by \eqref{bottomsize}, since a nonterminal one
would dominate all the other full classes. If $a\ge3$ and only $P$
points to $S$, the other $a-2$ classes are terminal with only $P$ as
an outside exit. Each points directly to $P$ by Lemma~\ref{witness}. Move one
witness from $P$ to $S$. The old $P$ is now short, the other full
classes point to it and the reverse witness is available. Thus an
open coloring exists.

In any open coloring apply Lemma~\ref{witness} to all $a-1$ full
classes, keeping $S$ and the exact sets of witnesses to $S$ fixed.
This preserves openness. Each full class has at least two direct
witnesses of degree $2b+1$. Call a vertex \emph{free} if all its
neighbors belong to $B$. For any specified full target $Y$, two
such witnesses in $Y$ are free at the minimum in that proof.
In the starting coloring we know only that they miss $S$ and
the direct witnesses of the other classes.

Our aim is to find a vertex $y\in B$ whose neighborhood consists
of one member of $S$ and two members of every full accessible class,
all of degree $2b+1$, with the pairs giving \emph{exactly} the direct
witnesses to $S$. Call this a \emph{paired configuration}. The
obstacle is that a request in $S$ may destroy the last direct move
from all but one class. We first treat the case with only two full
classes, in which that single remaining exit needs special care.

\subsection{Three accessible classes}

\begin{lemma}\label{three}
If $a=3$, no open coloring has a witness of degree $2b+2$ for a direct move to $S$.
\end{lemma}

\begin{proof}
Suppose a direct witness $w\in T$ has degree $2b+2$. Take the
other full class $X$ as target. Allow all maximum-access colorings
keeping $w$ in $T$ with its move, even those where $T$ alone points
to $S$. Thus $X$ stays terminal. Take $T,S$ as helpers with $\gamma=0$,
so $\eta=0$ and $k_x=d(x)-2b$. Select by Lemma~\ref{clean}.
We explain which one of the two helpers we may omit.

If the coloring is open, use $T$ whenever available. We need $S$
only in \eqref{lone}. Then $d(v)=5$, so $v$ misses $w$ by Ore.
If $X$ points to $T$, the path through $T$ works. Otherwise every
member of $X$ meets $T$. With $S,T$ fixed, Lemma~\ref{witness}
applied to $\{X\}$ with exit $S$ supplies direct witnesses of
degree $2b+2$. These too miss $v$.

If $T$ alone points to $S$, use $S$ whenever available. Its root
must miss $w$. Indeed a root seeing $w$ would have degree at most
four. Counting its two contacts at $X$ and one each at $T,S$,
it would see only $w$ in $T$. Move $w$ to $S$, insert the root
in $T$ and balance after deleting it, a contradiction. Thus
$X\to T\to S$ passes the test. We need $T$ itself only in
\eqref{lone}. Now $d(v)=5$ and every member of $X$ meets $S$.
Apply Lemma~\ref{witness} to $\{X\}$ with exit $T$. Its witnesses
of degree $2b+2$ miss $v$, so this test also succeeds.

In either case we omit at most one available helper and use the
sole one whenever \eqref{lone} requires it. For a run at $S$,
every later arrival misses $w$ even when $T$
is nonterminal. An original solo at $w$ could have replaced it
after $w$ moved to $S$, by clean deletion. For a run at $T$,
$w$ cannot leave since it is movable. The extra exchange at $X$
removes an immovable center, retaining the required first step
from $X$. The exit by $w$ does not use $X$. Thus the family is
preserved, including at a last-solo replacement. With $\eta=0$,
\Sec{capacity} gives the contradiction.
\end{proof}

\subsection{When a root meets every direct witness in one class}

\begin{lemma}\label{shift}
Suppose that in a clean open coloring a payer $v$ of degree
$2a-1$ meets $S$ once and every full accessible class twice.
In one such class $Y$ let its two neighbors be exactly the direct
witnesses to $S$. If $a=2$, or some other full accessible class
has no direct witness of degree $2b+2$ to $S$, there is a paired
configuration.
\end{lemma}

\begin{proof}
Apply the minimization of Lemma~\ref{witness} at $Y$ for the whole full group
keeping $v$ on the payer side. Here the two contacts at $Y$ are exactly its fixed
direct witnesses. The selection at $Y$ preserves $v$ for that reason. In a helper
run all positive-loss roots have degree at most $2a-2$ since $k_x=d(x)-2b\ge2$.
Hence $v$ cannot be the root. It cannot be an intermediate departure since it
doubles at $Y$.
A request with $S$ fixed uses only full helpers, so new members of
each helper meet $S$ and the old direct witnesses cannot leave. In the extra
two-color interchange both fixed witnesses stay. Thus the minimization is valid
even though $v$ might lose a contact elsewhere. At the selected minimum $B$ is
clean and both witnesses at $Y$ are free.

Move one of that pair to $S$. The old $Y$ is now short. All other full classes
still point to the enlarged $S$ since the moved vertex was free. This gives a
maximum-access near coloring. It is open by
definition if $a=2$. For $a\ge3$, if it were not open, the enlarged $S$ would be
the only donor, and Lemma~\ref{witness} on the other $a-2$ full classes would
require degree-$2b+2$ witnesses to the enlarged $S$ in every one of them. They
would also have missed the old $S$, contrary to the fixed witness sets. Now the
only neighbor of $v$ in the diminished $Y$ is free. If any direct witness to this
new vacancy misses $v$, put that witness and $v$ there in place of the free vertex
and give the latter to the donor. Balance by deletion of $v$. This is impossible.
The relevant deletion is available because
moving the free vertex did not change the clean payer side.
There are at least two witnesses of degree $2b+1$ per full class. Together with
the unique contact in the new short class these account for the whole degree
$2a-1$ of $v$. They are exactly its neighbors and give the paired configuration,
including the contact that might have been lost.
\end{proof}

\subsection{Finding the paired configuration}

\begin{proposition}\label{paired}
A paired configuration exists.
\end{proposition}

\begin{proof}
Suppose none exists. Fix a full target $X$ and minimize as in
Lemma~\ref{clean} over the open colorings, using all other accessible
classes as helpers. Again $\gamma=0$, $\eta=0$ and $k_x=d(x)-2b$.
Use all available full helpers. They are terminal and their direct
witnesses stay. We need only consider a request at $S$ in
\eqref{lone}. Here $h=a-1$, so
\[
  d(v)=2a-1,\qquad d_S(v)=1,\qquad
  d_U(v)=2\quad\text{for every full accessible }U .
\]

Call a full class blocked if $v$ sees all its direct witnesses.
The two neighbors of $v$ there are then exactly those witnesses, both
of degree $2b+1$. If all classes are blocked, Lemma~\ref{shift}
gives a paired configuration, including for $a=2$. If $a\ge3$
and all but one are blocked, apply the same lemma to a blocked
class. For $a\ge4$ another blocked class supplies its second
hypothesis, and for $a=3$ use Lemma~\ref{three}.

Thus at least two classes have direct witnesses missing $v$, or
one if $a=2$. To check the path test let $\mathcal K$ be the
classes that cannot reach $S$ using such a last witness. If
$j=|\mathcal K|>0$, then $j<a-1$. No class in $\mathcal K$ points
to an omitted full class, since that would give a path. Fix the
omitted classes, $S$ and the direct witness sets in $\mathcal K$.
This preserves openness and hence terminality, so
Lemma~\ref{witness} applies with exit $S$. It gives direct witnesses
of degree $2b+a-j>2b+1$ in $\mathcal K$. None can see the root
of degree $2a-1$, a contradiction.

The surviving exits persist by Lemma~\ref{fresh}. The extra
two-color exchange at $X$ removes an originally immovable center.
In the ordinary last-solo test at $X$ the recipient is immovable
at the near conclusion, so again no retained exit can be lost.
All comparisons preserve openness. We have justified every
required request, contradicting \eqref{surplus} by \Sec{capacity}.
\end{proof}

\section{The two odd shores}\label{reserve}

Fix $y$ from Proposition~\ref{paired} and put $W=N(y)$. We know
$|W|=2a-1$ and $d(w)=2b+1$ for every $w\in W$. The last count
will use $W$ as a reserve. For example, to put a payer on the
target we may need to choose its companion in $W$ and distribute
the remaining reserve vertices anew. This is why the assignment
of $W$ cannot be fixed in the final minimization.

\subsection{The two comparison families}

Fix the accessible names and a target name $X$. Let $\mathcal A$
be the family of all open paired configurations with this $y$ and
$W$ in which $X$ is full. The short class contains one member of
$W$. Each full class contains two, precisely its witnesses to the
short class. Subject to these conditions the assignment of $W$ is
arbitrary. Use the ordinary costs with $k_x=d(x)-2b$. Here $h=a-2$, $\gamma=0$ and $\eta=1$. Over
$\mathcal A$ minimize $\Phi(X,B)$, then maximize the number of
large payers, then minimize the number of exceptional bicliques.

At this coloring let $\mathcal A_0\subseteq\mathcal A$ fix the
current short class $S$ and the current assignment of $W$.
It contains our minimizer and hence attains the same three
successive optima. We use $\mathcal A_0$ for the comparison
\eqref{cost}. At a large unmarked center we may have to reassign
the reserve, so we shall compare with the larger family $\mathcal A$.

Indeed the selection at $X$ keeps its movable members, and $y$
sees two of these, so it cannot leave $B$. In the comparison of
Lemma~\ref{witness} we use only the $a-2$ full helpers. The payer
$y$ doubles in each and hence cannot start a request. It doubles
at $X$ as well, so it cannot be a continuation or a triangle entrant.
Every new member of a full class meets the unchanged $S$, and no
direct witness leaves, including in the extra exchange at $X$ or
the last-solo replacement. Thus the comparisons stay in
$\mathcal A_0$. Lemma~\ref{clean} gives cleanliness, so $B-y$
balances, and \eqref{cost} holds with $\eta=1$ and all available helpers used. The next
lemma concerns only the chosen minimizer.

\begin{lemma}\label{free}
In this selected coloring every vertex of $W$ has its entire neighborhood in $B$.
\end{lemma}

\begin{proof}
Write $w_0$ for the member of $W$ in $S$. By Lemma~\ref{witness}
the two direct witnesses in each full class miss both witnesses
in every other full class. Fix a full class $U$ with pair $w,w'$
and move $w$ to $S$. The other full classes point to $S+w$ and
$w$ points back to the new short class $U-w$. Thus access is
preserved. For $a=2$ this coloring is open. For $a\ge3$, if
$S+w$ were the sole donor, Lemma~\ref{witness} would give two
witnesses of degree $2b+2$ to $S+w$ in each other full class.
They would have missed the old $S$, whose only witnesses there
had degree $2b+1$. Thus the coloring is open in either case.

Every witness from $S+w$ to $U-w$ sees $y$. Otherwise put that
witness and $y$ in $U-w$ in place of $w'$, and put $w'$ in
$S+w$. This gives equality since $w'$ misses $S+w$ and $B-y$
balances. There are at least two such witnesses, and the only
neighbors of $y$ in $S+w$ are $w$ and $w_0$. Hence $w_0$ misses
$U-w$ and also $w$. Varying $U$ proves that $w_0$ was free in
the original coloring. This proves the lemma for $a=2$.

Now take a witness from any other full class to $U-w$. If it
misses $y$, put the two there for $w'$, send $w'$ to $S+w$ and
give $w_0$ to the donor. Again we could balance $B-y$. Thus the
witnesses from this class are exactly its original pair, the only
two neighbors of $y$ there. Both miss $U-w$ and already missed $w$.
Varying $U$ proves freeness for every pair. In all these trials
the payer set stays fixed until the deletion of $y$.
\end{proof}

Each of the two reserved members of $X$ contributes one to
\eqref{surplus}. They are the only positive inactive terms, since
any other such vertex would have degree $2b+1$ entirely into $B$
and hence would also miss $S$. A positive active term would force
the active sum in \eqref{surplus} to be strictly negative by
\eqref{cost} and \eqref{polynomial}, leaving less than two in all.
Since $d_x>2b$ implies $x\in F$, we have proved
\begin{equation}\label{corebound}
 d_B(x)\le2b\qquad(x\in X-W).
\end{equation}

Remove $W$ from the accessible classes and call the remaining sets
\emph{cores}. Each has size $s-2$. Write $C$ for the core of $X$
and $I$ for the set of payers missing some core. If $v\in I$
misses $w\in W$, put $v,w$ on a core missed by $v$ and distribute
the remaining $2a-2$ members of $W$ in pairs on the other cores.
Freeness and a balance of $B-v$ give equality. Thus every $v\in I$
sees all of $W$. One such edge gives $d(v)\le2r-(2b+1)=2a-1$, so
$N(v)=W$. In particular $y\in I$, every member of $I$ is isolated
in $B$, and $|I|\le2b+1$.

\subsection{Counting with two target places vacant}

We repeat the count of \Sec{local}, now omitting the payers in
$I$. The payer set still starts with $bs+1$ vertices, but the
target has lost two places. This difference determines the size
of the second shore.

\begin{lemma}[Core count]\label{corecount}
At the selected coloring, at least $2b+1$ payers miss a core.
\end{lemma}

\begin{proof}

Keep the other cores fixed. Mark $c\in C$ if it misses at least
one other core. Such a mark can be sent there since all members of
$W$ are free in this coloring. Start with $q=s$, $D=B$ and keep
the edges within $D$ and between $D$ and $C$. Keep also the
contacts of $D$ with $W$, called \emph{bars}. A bar forbids placing
the payer and that reserve vertex together. Bars introduced during
deletion are constraints for the lift. They need not be edges of $G$. We maintain
\begin{equation}\label{barbound}
\begin{aligned}
 |D|&=bq+1,\qquad |C|=q-2,\\
 d_D(v)+d_C(v)+d_W(v)&\le b+1+\epsilon_v \qquad (v\in D-I),\\
 d_D(v)+d_C(v)+d_W(v)&\le a \qquad (v\in D-I,\ d_W(v)>0).
 \end{aligned}
\end{equation}

The first bound on local degree counts a contact in each of the $a-1$ other cores.
The second uses $d(v)\le2a-1$ when $v$ meets $W$.
An unmarked center meets all other cores, so it satisfies the
center bound in \eqref{localbounds}. By \eqref{corebound} its
degree into $D$ is at most $2b$.

\paragraph{Deletion and restoration.}
Delete a regular unmarked center $c$ with $b+1$ payer neighbors
and a clique of $b$ solos at $c$. As before each deleted vertex
has at most one port. If none of the solos has a port in $W$,
use \Sec{lift}. Otherwise choose such a reserve port $w$. When
all ports exist, impose a bar between $w$ and the payer port $v$
of $c$. With a missing port no new bar is needed.

To check the new bar, the deleted solo supplying $w$ has $b$
clique incidences and one bar. It is regular by \eqref{barbound}
and adjacency to $c$. Thus $w$ is nonlarge by the sign inequality,
and $v$ is nonlarge by adjacency to $c$. In particular
$2b+1=d(w)\le r$, so $b+1\le a$. At $v$ the bar replaces the
incidence with $c$. If the bar already existed, the local degree
decreases. Both bounds in \eqref{barbound} therefore hold at $v$,
and the new bar respects the original signs. Internal payer degrees
never increase. No retained payer loses a bar during the reduction.
Members of $I$ have no payer or core neighbors and can be neither
ports nor deleted solos.

On restoration a member of $W$ assigned outside the local palette
forbids no local color. If $w$ is assigned to the target, the bar
forces $v$ to have a different color. A missing port by itself
precludes a common forbidden color. Thus the lists of \Sec{lift}
again give a restoration. As there, we test for a lost last
contact immediately after each deletion, while the preceding
internal degree bound still holds.

\paragraph{Filling the cores.}
A payer outside $I$ missing $C$ brings the target to size $q-1$.
It needs one companion in $W$ and excludes at most $a$ by
\eqref{barbound}. Two independent solos replacing an unmarked
center also leave one place. Each has a center contact, so
together they exclude at most $2(a-1)$ reserve members. In either
case $|W|=2a-1$ suffices, and the other cores take pairs. For
$b=2$ the path argument of \Sec{local} puts only the two chosen
solos in the target.

A solo replacing an exported mark leaves the target at size $q-2$
and excludes at most $a-1$ members of $W$. At least $a\ge2$ are
available. Give it two, leaving $2a-3$ for the other cores, one
of which has received the mark. Each restoration adds one vertex
to each local class. Thus each operation gives equality whenever
the remaining payer graph balances.

\paragraph{Retaining an extra move.}
For $b\ge3$ repeat the recording rule of \Sec{prefix}. Let $w$ be
an unrecorded solo of internal degree $b+\epsilon_w$ at a regular
unmarked center of payer degree $b+1$. It has no bar by
\eqref{barbound}. If another solo $v$ misses $w$, balance $D-v$.
A center meeting each color once permits the
two-entrant operation. Otherwise insert it in a missed color,
put $v$ in the target and keep the move of $w$ to the target.
Give the target two members of $W$ avoiding the at most $a-1$
bars of $v$. Leave the original short class one short and fill
the others. Each full class has a reserve witness missing the
short class, which consists of its original core and one reserve
vertex. Since $w$ has no bar now and a retained payer never loses
a bar, it had none at any earlier step. In the common lift no
reserve member outside the target forbids a local color. Thus the
lists of \Sec{prefix} preserve the move of $w$ to the target,
contradicting maximum access.

At a first record a payer cannot see all $b$ deleted payers, so it
sees the regular center and $b-1$ deleted payers. It is nonlarge.
If it sees a surviving center too, \eqref{barbound} forces regularity
and no bar. If it is solo with a bar, its internal degree is at most
$b-1$. In the remaining case, internal degree $b$ would make it
regular with no bar and allow the previous test with the missed
deleted payer. Thus it retains internal degree at most one after
deletion. In particular a low payer now seeing a surviving center
could never have been recorded, since it would have seen that
center at its first record. These are precisely the facts used
in the insertion check of \Sec{local}.

\paragraph{A large unmarked center.} Let $v$ be a solo at such a center $c$. Balance $D-v$ and
put $v$ in the target with two reserve vertices avoiding its bars.
There are at most $2b-1$ remaining neighbors of $c$ in $D$ by
\eqref{corebound}. Insert $c$ into a missed payer color, or displace
its unique neighbor in a color met just once. The displaced neighbor
is low and has a free local color by \eqref{barbound}, counting
the bars. If this color is the target, use only one of the two
chosen reserve members there and complete the coloring.

Otherwise lift to a near coloring, leaving the original short class
short. The assignment of $W$ may have changed. To compare with our
minimum we verify membership in $\mathcal A$ directly.

\begin{enumerate}
\item Each surviving member of a full core had a neighbor in the
\emph{short core}. It was not one of the two direct witnesses,
and freeness at the chosen minimum ruled out a neighbor in the
reserve. This contact persists. Each new target core member meets
every other core by its origin, either a payer outside $I$ or an
unmarked deleted center.
\item The short class consists of its old core and one member of
$W$. Each assigned pair misses both, so the pairs are exactly the
witnesses to the short class. This gives openness, and $y$ remains
on the payer side with precisely the neighborhood $W$. Thus the
new coloring belongs to $\mathcal A$.
\item Surviving target centers have gained no payer neighbors.
Every incoming target member outside $W$ is nonlarge and meets
all other accessible classes, so it has at most $b+1$ payer
neighbors. For members of $W$ the cost vanishes since $k_x=1$.
Only nonlarge payers have left $B$, and the large vertex $c$
has entered.
\end{enumerate}
The cost has not increased and the number of large payers has
increased, contradicting the second optimum in $\mathcal A$.
The comparison used freeness only in the original coloring.
In particular the reassignment need not preserve $\mathcal A_0$,
which was used only for the helper exchanges.

\paragraph{The count.}

At exhaustion every payer outside $I$ meets the remaining target
core. Distribute its unit equally among those neighbors. A center
receiving a solo is unmarked and nonlarge. At a regular center of
payer degree $b+1$ the pair argument of \Sec{local} applies.
For $b\ge3$ the recording test gives the required signed bound
at every remaining neighbor, and an edge at the inserted center
has degree sum at most $2b-1$. For $b=2$ the two selected solos
have a common permissible reserve member. Hence a center with
a solo receives at most $b$. Every other center receives at most
$d_x/2\le b$ by \eqref{corebound}. There are $q-2$ centers, so
\[
                  bq+1-|I|\le b(q-2).
\]
This includes $q=2$, when the target core is empty and any payer
outside $I$ would fail the contact test. In all cases $|I|\ge2b+1$.
\end{proof}

\subsection{Completion of the proof}

By Lemma~\ref{corecount} and the opposite bound, $|I|=2b+1$.
Each member of $I$ has neighborhood $W$, and each member of $W$
has degree $2b+1$. Thus $I$ and $W$ form a component
$K_{2a-1,2b+1}$. Its shores are odd and their sizes sum to $2r$,
contrary to admissibility.

For $r=3$ either $b=1$ or $(a,b)=(1,2)$. Proposition~\ref{one}
and the two-color case of Lemma~\ref{count} cover these possibilities
without a smaller-palette theorem. Every use of induction was at
$3\le b<r$. The padding of \Sec{near} gives the assertion at every
positive order.\hfill$\square$

\section{Setting aside vertices of large degree}\label{extension}

We give an application in which some edge sums can be much larger
than $2r$. We shall build a separate class around each of $t$ specified
vertices and use the theorem with $b=r-t$ colors on what remains.
The difficulty is to meet every obstruction to the last step while
there is still room in these $t$ classes.

For a graph $H$ with $\theta(H)\le2b$, the components listed
below will be called \emph{exceptional} at $b$.
\[
 \begin{array}{ll}
 b\ge3 & K_{b+1}\text{ and the odd bicliques at }b,\\
 b=2   & \text{odd cycles and }K_{1,3},\\
 b=1   & K_2.
 \end{array}
\]
Every edge of such a component has degree sum $2b$. Thus deleting
vertices that meet every exceptional component leaves none. The
remainder has an equitable $b$-coloring by the theorem for $b\ge3$.
For $b=2$ it consists of paths and even cycles, and for $b=1$ it is
edgeless. Also $H$ is $(b+1)$-colorable, since every nonempty subgraph
has a vertex of degree at most $b$.

\begin{proposition}\label{setaside}
Let $n=|G|>r\ge3$, $1\le t<r$, $b=r-t$ and
$w=\max\{1,\lfloor n/r\rfloor-1\}$. Let $Z=\{z_1,\ldots,z_t\}$
and $H=G-Z$. Suppose that
\begin{equation}\label{ordered}
 \theta(H)\le2b,\qquad |N_G(z_i)\cap V(H)|\le2b+(t-i)w
 \quad(1\le i\le t).
\end{equation}
If no exceptional component of $H$ at $b$ is complete to $Z$, then
$G$ has an equitable $r$-coloring in which the vertices of $Z$ have
distinct colors.
\end{proposition}

\begin{proof}
Write $n=rs+\ell$, $0\le\ell<r$, and let $m$ be the number of
exceptional components. Say that an index $i$ can serve a component
if $z_i$ has a nonneighbor in it. We first assign each exceptional
component to an index that can serve it. We claim that any
integer capacities $c_i\ge w$ with $\sum c_i\ge m$ suffice.

Indeed, let $X$ be a proper nonempty set of $u$ indices and let $j$
be the largest index outside $X$. Every component that can be served
only from $X$ is complete to $z_j$. Each has at least $b+1$ vertices,
whereas $z_j$ has at most
\[
          2b+uw < (uw+1)(b+1)
\]
neighbors in $H$. There are at most $uw$ such components. The empty
set is covered by hypothesis and the full set by total capacity.
Hall's theorem, with $c_i$ copies of $i$, gives the assignment.

\smallskip
\noindent\emph{Classes of size at least two.}
Suppose $s\ge2$. In the nondecreasing list of desired class sizes,
give the first $t$ sizes $s_i$ to $z_1,\ldots,z_t$, respectively.
Take $c_i=s_i-1$. The total number of places beside these vertices is
\[
             C=t(s-1)+\max\{0,\ell-b\}.
\]
If $t\ge2$, then $C\ge s$ and
\[
      m(b+1)\le |H|\le C+b(s+1)<(C+1)(b+1).
\]
If $t=1$, then $C=s-1$ and $|H|=(b+1)s+\ell-1$.
The only possibility with $m>C$ is $m=s$ and $\ell\ge1$.
In that case take one nonneighbor from each exceptional component
to form a class of size $s+1$ with $z_1$. The remaining $b$ classes
can be filled equitably since $bs+\ell-1$ vertices remain.

We may now use the assignment. Form the classes in order. Just
before step $i$ at least $bs_i+(t-i+1)(s_i-1)$ vertices of $H$
remain. By \eqref{ordered} at least
\[
 bs_i+(t-i+1)(s_i-1)-2b-(t-i)w
 \ \ge\ (b+1)(s_i-2)+1
\]
of them miss $z_i$. A maximum independent set among these nonneighbors
has size at least $s_i-1$. It meets every as yet untouched component
assigned to $i$, since any missed one would supply a further vertex.
Keep one vertex from each of these components and trim the set to
$s_i-1$ vertices. This fills the class and proves that all exceptional
components have been met by the time we use the last $b$ colors.

\smallskip
\noindent\emph{Singletons and pairs.}
Suppose $s=1$. Now $|H|=b+\ell\le2b+t-1$, so
$m\le\min\{t,\ell\}$ by the lower bound $b+1$ on component size.
Use $c_i=1$. In the bipartite graph of nonedges between $Z$ and $H$
the assignment gives a matching of size $m$ meeting every exceptional
component. We need at least $\ell-b$ pairs across this cut to leave
at most $2b$ vertices in $H$. If $p=\ell-b>0$, the last $p$ indices
in order have at least $1,2,\ldots,p$ nonneighbors in $H$,
respectively, by \eqref{ordered}. Thus a matching of size $p$ exists.
Augment the first matching up to size $\max\{m,\ell-b\}$, preserving
all previously matched vertices. Use these pairs and make the
unmatched vertices of $Z$ singletons. Between $b$ and $2b$ vertices
of $H$ remain, with no exceptional component.
\end{proof}

\subsection*{A degree sequence condition}

Cheng, Li, Sun and Wang~\cite[Conjecture~8.1]{CLSW} ask whether the
two degree inequalities below suffice on their own. At order $rs$
with $s\ge2$, complementation gives the clique factor conjecture of
Balogh, Kostochka and Treglown~\cite[Conjecture~7]{BKT}. They proved
it when no vertex of degree below $(s-1)r$ in the complement lies
in a $K_{s+1}$ there~\cite[Theorem~18]{BKT}. Li and
Zhang~\cite[Theorem~1.8]{LZ} give the full triangle case $s=3$.

\begin{corollary}\label{sequence}
Let $n>r\ge3$ and let $d_1\ge\cdots\ge d_n$ be the degrees of $G$.
Suppose
\begin{equation}\label{ds}
 d_i<2r-i\quad(1\le i<r),\qquad d_{r+1}<r.
\end{equation}
If some clique $Z$ of order $t<r$, possibly empty, satisfies
$\theta(G-Z)\le2(r-t)$, then $G$ has an equitable $r$-coloring.
\end{corollary}
\begin{proof}
Order $Z$ by decreasing degree and put $b=r-t$.
The $i$th vertex has at most $d_i-(t-1)\le2b+t-i$ neighbors
outside $Z$. An exceptional clique complete to $Z$ would give
a $K_{r+1}$, and a cycle of length at least five when $b=2$
cannot be complete to the last vertex of $Z$.
For an odd biclique complete to $Z$, let $m\le b$ be its smaller
shore size. If $m<b$, the $t+m$ vertices of $Z$ and that shore
have degree at least $2r-(t+m)$, violating \eqref{ds}.
If $m=b$, all $t+2b$ vertices have degree at least $r$, again
impossible. Apply Proposition~\ref{setaside}, or the main theorem
if $Z$ is empty.
\end{proof}

For example, join the centers of two disjoint stars so that their
final degrees are $2r-2$ and $2r-3$. Add isolated vertices to reach
order $rs$ for any $s\ge4$. The central edge has degree sum $4r-5$,
but deleting the first center leaves Ore degree $2r-3$.
The first center and $s$ isolated vertices form an independent set,
so the extra hypothesis of \cite[Theorem~18]{BKT} fails.

\begin{proposition}\label{nonneighbor}
Let $n>r\ge3$. Suppose \eqref{ds} holds and $d_2\le r$.
Fix a vertex $x$ of maximum degree, put $s=\lceil n/r\rceil$,
and let $k$ count the vertices of degree $r$ outside the closed
neighborhood of $x$. Then $G$ has an equitable $r$-coloring if
$k\le1$, or if $2k\le s$ and $G-x$ is $K_r$-free.
In particular, \eqref{ds} alone suffices for $r=3$.
\end{proposition}

\begin{proof}
For $r=3$ we have $d_1\le4$, $d_2\le3$ and $d_4\le2$.
If $\theta(G)\le6$, use Corollary~\ref{sequence} with $Z=\varnothing$
(the Ore input here is already \cite[Theorem~12]{KK}). Otherwise
$x$ has degree four and sees one of at most two vertices of degree
three, so $k\le1$.

If $\Delta(G)\le r$, apply Corollary~\ref{sequence} with $Z=\varnothing$.
Otherwise $r+1\le d(x)\le2r-2$. Pad to order $rs$ by a disjoint
clique of order less than $r$ as in \Sec{near}. Its vertices have
degree at most $r-2$, so all hypotheses persist. We induct on
$s$, the case $s=1$ being immediate.

If $G-x$ contains a $K_r$, then $k\le1$. Delete the clique.
The degree bounds persist. If the maximum degree is still above
$r$, only $x$ can attain it and $k$ cannot increase. Color the
remainder by induction or the maximum degree case. Each clique vertex forbids at most
one color, and some vertex forbids none since at most $r-1$ vertices
other than $x$ have degree at least $r$. Hall's theorem lets us
use every color once on the clique.

We may thus assume $G-x$ is $K_r$-free and $2k\le s$.
Put $T=V(G)\setminus N_G[x]$. Then $|T|\ge r(s-2)+1$. Every
nonempty subgraph of $G[T]$ has a vertex of degree less than $r$,
since a subgraph of minimum degree $r$ would need at least $r+1$
vertices of degree at least $r$. Thus a maximum independent set
$I$ of $G[T]$ has size at least $s-1$.

By maximality, each of the $k$ vertices counted in the statement
lies in $I$ or has a neighbor there. Retain one such representative
in $I$ for each, giving a set $P$ of size $p\le k$. Thus
$G-(P\cup\{x\})$ has maximum degree at most $b=r-1$. Its $m$
exceptional components at $b$ are $b$-regular and each has order
at least $2r-2$, since cliques are excluded and the bicliques must
have equal shores.

Every neighbor of $x$ in these components has degree $r$ in $G$.
There are at most $r-1-k$ such neighbors by \eqref{ds}. Since $x$
misses $P$, we obtain
\[
 r+1\le d(x)\le rs-1-p-m(2r-2)+r-1-k.
\]
If $m\ge s-p$, this gives $(r-2)s\le(2r-3)p-k-3\le(2r-4)k-3$,
contrary to $s\ge2k$. Hence $p+m\le s-1$.

Each exceptional component contains a vertex of degree less than
$r$ in $G$. All its neighbors lie in the component, so it belongs
to $T$ and maximality forces $I$ to meet the component.
Trim $I$ to $s-1$ vertices, keeping $P$ and one from each exceptional component.
With $x$ this gives the first class. Saturation and the equitable
$b$-coloring of the remainder finish the proof.
\end{proof}

\subsection*{The exact obstruction for one specified vertex}

Already for $t=1$ a component complete to $Z$ need not prevent a
coloring. The following describes exactly when it does.

\begin{corollary}\label{cone}
Let $r\ge3$, $x\in V(G)$, $d_G(x)\le2r-2$ and
$\theta(G-x)\le2r-2$. Then $G$ has no equitable $r$-coloring
if and only if it contains $K_{r+1}$ or has the following form.
One component consists of $x$ joined to every vertex of an odd
biclique at $r-1$. The rest consists of disjoint copies of $K_r$
(possibly none) and at most one additional component, either an
isolated vertex or, only for $r=3$, a $K_{1,3}$.
\end{corollary}

\begin{proof}
We can assume $|G|>r$ and exclude $K_{r+1}$. By
Proposition~\ref{setaside} the only case to consider is an odd
biclique at $b=r-1$ complete to $x$, since a longer odd cycle
when $b=2$ would exceed the degree bound at $x$. The biclique
uses up all $2b$ neighbors of $x$, giving the stated component $D$.

Pad $G$ by a disjoint $K_j$, $0\le j<r$, to order $r(q+2)$.
This preserves equitable colorability in both directions, since
the new vertices can fill the smaller classes. The remainder $R$
outside $D$ now has order $rq+1$ and $\theta(R)\le2b$.

If $R$ has fewer than $q$ exceptional components at $b$, take
an independent set of size $q-1$ meeting all of them. A maximum
independent set meets each and has size at least $q+1$, so we
can trim it as before. The remaining $bq+2$ vertices have an
equitable $b$-coloring. Thus on $R$ we have one class of size
$q-1$, two of size $q+1$ and the others of size $q$. Complete
them on $D$ by a triple on one shore, a singleton on the other,
$x$ alone and pairs, matching the triple with the smallest class.

Otherwise there are exactly $q$ exceptional components, each of
order at least $r$. The only possibilities are $q$ copies of $K_r$
and an isolate, or, for $r=3$ and $q\ge1$, $q-1$ triangles and
a $K_{1,3}$. Indeed an odd biclique has order $2r-2$ and a
nontriangular odd cycle has order at least five.
Remove the $K_r$ components, each of which uses every color once.
In the first case $x$ must pair with the isolate, leaving two odd
shores to be paired. In the second case the two universal vertices
of $D$ each need two vertices of the star, which cannot be split
into two independent pairs. Both cases fail. The padding clique
can occur in these lists only for $j=0$ or $1$, giving exactly
the unpadded graphs in the statement.
\end{proof}

Both bounds in Corollary~\ref{cone} are sharp. Take $x$ to be the
center of $K_{1,2r-1}$ or a vertex on the three-vertex shore of
$K_{3,2r-3}$. In the first graph $d_G(x)=2r-1$ and $G-x$ is
edgeless. In the second $d_G(x)=2r-3$ and $\theta(G-x)=2r-1$.
Neither graph has the listed form, and both fail by parity.

\clearpage
\paragraph{Verification.}
The proofs above are analytic. The accompanying Lean~4 development
proves the theorem and the Chen--Lih--Wu corollary, as well as
\cite[Theorem~1]{KK} for $r\ge2$ in its $(r+1)$-color formulation.
The statements in \nolinkurl{KKOre.SpecGate} are expanded in
\nolinkurl{KKOre.Audit}. The main statement counts empty classes and excludes the indicated
components up to isomorphism.
The exported proofs use only propositional extensionality, choice
and quotient soundness. The formal proof uses a different cost
estimate for the comparisons in Sections~\ref{requests}--\ref{short}. The comparison
with $k_x=1$ active, the results on disconnected graphs and
prescribed edges, and \Sec{extension} are proved here on paper.

The accompanying Python program checks the polynomial identities
in \eqref{polynomial} by coefficient comparison. Its finite tests
include all labeled six-vertex graphs with $\theta\le6$, recovery
of generated exchange histories on disjoint pieces and replay
with one or two prescribed substitutions. Separation, arbitrary
runs and the validity of the comparison families are proved in the text.

\paragraph{Author contributions and use of AI.}
Peiwei Wu and Qian Peng conceived the research program, shaped the mathematical framework and proof strategy, and take responsibility for the content of the paper. An AI assistant (Antigravity) contributed to proof exploration, verification scripting, Lean 4 formalization, and manuscript drafting.

\pdfbookmark[1]{References}{refs}

{\small
\begin{thebibliography}{KKMY}
\setlength{\itemsep}{4pt plus 1pt}
\bibitem[BKT]{BKT} J. Balogh, A. Kostochka and A. Treglown,
\doi{10.37236/3173}{On perfect packings in dense graphs},
Electron. J. Combin. \textbf{20} (2013), no.~1, Paper~57, 17~pp.
\bibitem[CLW]{CLW} B.-L. Chen, K.-W. Lih and P.-L. Wu,
\doi{10.1006/eujc.1994.1047}{Equitable coloring and the maximum degree},
European J. Combin. \textbf{15} (1994), no.~5, 443--447.
\bibitem[CLSW]{CLSW} Y. Cheng, Z. Li, W. Sun and G. Wang,
\href{https://arxiv.org/abs/2511.03957}{A step toward Chen--Lih--Wu conjecture},
preprint, arXiv:2511.03957 (2025).
\bibitem[ERT]{ERT} P. Erd\H{o}s, A.~L. Rubin and H. Taylor,
\href{https://www.renyi.hu/~p_erdos/1980-07.pdf}{Choosability in graphs},
Congr. Numer. \textbf{26} (1980), 125--157.
\bibitem[HS]{HS} A. Hajnal and E. Szemer\'edi,
Proof of a conjecture of P. Erd\H{o}s, in \emph{Combinatorial Theory
and Its Applications, II} (Balatonf\"ured, 1969), Colloq. Math. Soc.
J\'anos Bolyai \textbf{4}, North-Holland, Amsterdam, 1970, 601--623.
\bibitem[KK08]{KK} H.~A. Kierstead and A.~V. Kostochka,
\doi{10.1016/j.jctb.2007.07.003}{An Ore-type theorem on equitable coloring},
J. Combin. Theory Ser. B \textbf{98} (2008), no.~1, 226--234.
\bibitem[KK09]{KK09} H.~A. Kierstead and A.~V. Kostochka,
\doi{10.1016/j.jctb.2008.06.007}{Ore-type versions of Brooks' theorem},
J. Combin. Theory Ser. B \textbf{99} (2009), no.~2, 298--305.
\bibitem[KK10]{KK10} H.~A. Kierstead and A.~V. Kostochka,
\doi{10.1007/s00493-010-2420-7}{Equitable versus nearly equitable coloring and the Chen--Lih--Wu conjecture},
Combinatorica \textbf{30} (2010), no.~2, 201--216.
\bibitem[KK12]{KK12} H.~A. Kierstead and A.~V. Kostochka,
\doi{10.1002/jgt.20630}{Every 4-colorable graph with maximum degree 4 has an equitable 4-coloring},
J. Graph Theory \textbf{71} (2012), no.~1, 31--48.
\bibitem[KKMY]{KKMY} H.~A. Kierstead, A.~V. Kostochka, T. Molla and E.~C. Yeager,
\doi{10.1007/s12188-016-0168-8}{Sharpening an Ore-type version of the Corr\'adi--Hajnal theorem},
Abh. Math. Semin. Univ. Hambg. \textbf{87} (2017), no.~2, 299--335.
\bibitem[KKY]{KKY} H.~A. Kierstead, A.~V. Kostochka and E.~C. Yeager,
\doi{10.1016/j.jctb.2016.05.007}{On the Corr\'adi--Hajnal theorem and a question of Dirac},
J. Combin. Theory Ser. B \textbf{122} (2017), 121--148.
\bibitem[KN]{KN} A.~V. Kostochka and K. Nakprasit,
\doi{10.1016/j.tcs.2005.09.031}{On equitable $\Delta$-coloring of graphs with low average degree},
Theoret. Comput. Sci. \textbf{349} (2005), no.~1, 82--91.
\bibitem[LZ]{LZ} M. Li and L.-P. Zhang,
\href{https://arxiv.org/abs/2612.07708}{The triangle case of the Balogh--Kostochka--Treglown conjecture and a directed extension},
preprint, arXiv:2612.07708 (2026).
\bibitem[LW]{LW} K.-W. Lih and P.-L. Wu,
\doi{10.1016/0012-365X(94)00092-W}{On equitable coloring of bipartite graphs},
Discrete Math. \textbf{151} (1996), nos.~1--3, 155--160.
\bibitem[M]{M} W. Meyer,
\doi{10.1080/00029890.1973.11993408}{Equitable coloring},
Amer. Math. Monthly \textbf{80} (1973), no.~8, 920--922.
\bibitem[PW1]{PW} Q. Peng and P. Wu,
Proof of the Chen--Lih--Wu conjecture on equitable coloring,
Zenodo, December 2026, \doi{10.5281/zenodo.25153755}{doi:10.5281/zenodo.25153755}.
\bibitem[PW2]{Alg} Q. Peng and P. Wu,
Fast equitable coloring under the strict Ore bound and algorithms at equality,
Zenodo, December 2026, \doi{10.5281/zenodo.25140776}{doi:10.5281/zenodo.25140776}.
\end{thebibliography}}
\end{document}